\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.86in,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counting partial Hadamard matrices at every fixed exponent above one},
 pdfsubject={The infimum of the admissible counting exponents is one}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{countingcorollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cB}{\mathcal B}

\newcommand{\cT}{\mathcal T}

\newcommand{\Ent}{\operatorname{D}}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\op}{\mathrm{op}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\T}{\mathsf T}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,d}
\allowdisplaybreaks[1]
\newcommand{\cM}{\mathcal M}

\newcommand{\ii}{\mathrm i}
\newcommand{\Frob}{\mathrm F}

\title[Counting partial Hadamard matrices]{Counting partial Hadamard matrices\\ at every fixed exponent above one}
\author{David A. Levin}
\email{dlevin@uoregon.edu}
\address{University of Oregon}
\date{December 21, 2026}
\begin{document}
\begin{abstract}
We prove a uniform asymptotic formula for the number of labelled
\(M\times N\) partial Hadamard matrices when \(4\mid N\) and
\(M\le N^{1-\delta}\), for every fixed \(\delta>0\). It follows that
the infimum of the admissible counting exponents in \cite[Problem~23c]{OC23c}
is one. Whether this infimum is attained remains open.
We also prove the formula with logarithmic error \(O(M/N)\) for
\(M\le N/(\log N)^{128}\). The proof combines Fourier inversion
for a single row, a uniform expansion of the central integral,
and a comparison of column moments by row deletion.
A finite Gaussian recursion controls the error when the order of
the expansion grows with \(N\).
\end{abstract}

\maketitle
\section{Main result and the counting exponent}
For \(4\mid N\), let \(\cB_M(N,2)\) consist of all \(M\times N\)
sign matrices \(H\) with \(HH^\T=NI_M\). Rows and columns are labelled.
Write
\[
 A_{M,N}=2^{MN+(M-1)^2}(2\pi N)^{-M(M-1)/4},\qquad
 p_k=k/N,\quad u_k=1-p_k .
\]
\begin{theorem}\label{thm:main}
Fix \(0<\delta<1\). Uniformly for \(1\le M\le N^{1-\delta}\)
as \(N\to\infty\) through multiples of four,
\begin{equation}\label{main}
 \boxed{\displaystyle
 |\cB_M(N,2)|=(1+o_\delta(1)) A_{M,N}
 \prod_{k=0}^{M-1}
     u_k^{-(N-k-1)/2}
     \exp\!\left(-\frac k2+\frac{k}{2(N-k)}\right) .}
\end{equation}
In fact, the logarithmic error is \(O_\delta(M(\log N)^{C_\delta}/N)\).
\end{theorem}

\subsection*{The counting exponent}
In the notation of \cite[Problem~23c]{OC23c}, put \(M=n\) and \(N=4t\),
where \(n\ge2\) and \(t\ge1\) are integers.
Call \(\alpha\ge1\) \emph{admissible} if the count
\(N_{n,4t}=\lvert\cB_n(4t,2)\rvert\) admits a uniform asymptotic formula
throughout the regime \(t/n^\alpha\to\infty\). Write \(\mathcal E\)
for the set of admissible exponents. Following Problem~23c, we write
\(C_{23c}=\min\mathcal E\) for the smallest admissible exponent,
provided this minimum exists.

\begin{countingcorollary}
Every fixed \(\alpha>1\) is admissible. In particular,
\[
             (1,\infty)\subseteq\mathcal E\subseteq[1,\infty),
             \qquad \boxed{\inf\mathcal E=1}.
\]
Consequently, if \(C_{23c}\) exists, then \(C_{23c}=1\).
\end{countingcorollary}
\begin{proof}
Fix \(\alpha>1\) and set \(\delta=1-1/\alpha\). Since
\(t/n^\alpha\to\infty\), eventually \(n\le(4t)^{1/\alpha}=N^{1-\delta}\).
Theorem~\ref{thm:main} therefore supplies one formula, \eqref{main},
for every such \(\alpha\). Since admissible exponents are at least
one, their infimum is one. Any minimum must equal the infimum.
\end{proof}

\noindent\textbf{Attainment.}
The remaining question in Problem~23c is whether \(1\) itself is
admissible. If it is, then \(\mathcal E=[1,\infty)\) and \(C_{23c}=1\).
Otherwise \(\mathcal E=(1,\infty)\) and there is no smallest
admissible exponent. Deciding between these possibilities requires
understanding the full regime \(t/n\to\infty\), or equivalently
\(N/M\to\infty\).

\smallskip\noindent\textbf{Logarithmic separation.}
Theorem~\ref{thm:log} extends \eqref{main} to
\(M\le N/(\log N)^{128}\) with logarithmic error \(O(M/N)\).
Section~\ref{sec:quant} also shows that this product fails for some
\(M\) of order \(N/\log N\), leaving other formulas possible.

\subsection*{Two contributions}
At height \(k\) write \(p=k/N,\ u=1-p\). The two scalar factors in the
product are
\begin{equation}\label{scalars}
 Z_*(p)=u^{-(N-k)/2}e^{-k/2},\qquad
 Q(p)=\sqrt u\,e^{p/(2u)}.
\end{equation}
The first comes from changing the variance to remove all terms of
degree two in a one-dimensional Gaussian expansion. The second comes
from averaging the remaining terms over the previous rows. In particular,
\[
 \log Z_*(p)=-\frac N2\sum_{d\ge2}\frac{p^d}{d(d-1)},\qquad
 \log Q(p)=\frac12\sum_{d\ge2}\frac{d-1}{d}p^d .
\]
For \(M=o(N^{2/3})\), summing gives
\[
 \log\frac{|\cB_M(N,2)|}{A_{M,N}}=
 -\frac{M(M-1)(2M-1)}{24N}
 -\frac{\binom M4}{2N^2}-\frac{\binom M5}{N^3}+o(1).
\]
Here the terms at order \(N^{-2}\) per step start with
\(-k^3/12+k^2/4\), and those at order \(N^{-3}\) start with
\(-k^4/24+k^3/3\). The difference from the displayed binomial
expression sums to \(O(M^2/N^2+M^4/N^3+M^6/N^4)\) before the
error in \eqref{main}. The product retains the higher terms when
\(M\) is larger.

The normalization follows de Launey and Levin~\cite{dLL}.
For the cubic scale see Davis~\cite{Davis}. We use the row extension
approach of Lin~\cite{Lin}, the perspective on the next corrections
in~\cite{CCB}, and the trigonometric recursion in~\cite[Section~4]{Blackthorn}.
The fixed quadratic width argument in~\cite{Levin} is background.
We give all the counting estimates used here.

\subsection*{Structure of the proof}
There are two different exceptional sets to control. Additional Fourier
peaks can increase the number of extensions, while large inner products
of columns can change the central integral. We first obtain estimates
for that integral valid for \emph{every} orthogonal prefix. This permits
a simultaneous induction on the peak count and the fourth powers of
the column inner products. After the induction the irregular matrices
have exponentially small mass. A separate row deletion argument then
gives enough accuracy for the typical column moments. Section~\ref{sec:mom} performs the average
and obtains \(Q\).

\section{One row and the central integral}\label{sec:pre}
Set \(J=\lfloor N^{1-\delta}\rfloor,\ L=\log N\). Unless otherwise stated
\(1\le k\le J\), and constants may depend on \(\delta\).
Write \(H\) for an orthogonal prefix of height \(k\), \(c_j\) for its
columns, and
\[
 B=H/\sqrt N,\qquad P=B^\T B,\qquad R=P-pI,\qquad
 T=\sum_{a\ne b}P_{ab}^4,\qquad m_\infty=\max_{a\ne b}|P_{ab}|.
\]
Thus \(BB^\T=I,\ P^2=P,\ P_{jj}=p,\ \norm R_{\op}\le1\).
Write \(p=p_k\), \(u=u_k\), and use \(R_H\) for an extension count.

For a \(k\times N\) sign matrix \(H\) with columns \(c_j\), put
\[
 \Psi_H(\theta)=\sum_{j=1}^N\sin^2(c_j\cdot\theta),\qquad
 \Lambda_k=\tfrac{\pi}{2}\{z\in\Z^k:\textstyle\sum_i z_i\ \text{even}\}.
\]
Let \(\cT_k=\R^k/\Lambda_k\) with Lebesgue measure, of volume
\(2(\pi/2)^k\). A ball on this torus is the image of a Euclidean ball.
The function \(\Psi_H\) is periodic modulo \(\Lambda_k\).

For orthogonal \(H\), define the weighted number of extensions
\[
 R_H(v)=\sum_{\substack{x\in\{-1,1\}^N\\Hx=0}}e^{x\cdot v},\qquad
 A_k=2^{N+2k-1}(2\pi N)^{-k/2},\qquad V_k=A_k Z_*(p_k) .
\]
At height zero all sign rows are allowed and \(A_0=V_0=2^N\). Then
\(\prod_{k=0}^{M-1}A_k=A_{M,N}\).
With \(G_k=(2\pi/N)^{k/2}\), Fourier inversion gives
\begin{equation}\label{eq:fourier}
 \frac{R_H(v)}{A_k}
 =\frac{1}{G_k}\int_{\cT_k}\prod_{j=1}^N\cos(c_j\cdot\theta-i v_j)\dd\theta.
\end{equation}
Indeed, for a shift \(\pi z/2\in\Lambda_k\), each factor changes by
\((-1)^{c_j\cdot z/2}\). The product of these signs is unchanged if
we flip columns to normalize the first row. Then all other rows sum
to zero and the sign is \((-1)^{Nz_1/2}=1\). The ordinary torus
modulo \(2\pi\Z^k\) contains \(2^{2k-1}\) cells. This proves
\eqref{eq:fourier} for arbitrary first rows.

For real \(u,w\), \(|\cos(u-iw)|^2=\cos^2 u+\sinh^2 w\) gives
\begin{equation}\label{eq:tilt}
 |\cos(u-iw)|\le e^{Cw^2-\sin^2 u/2},\qquad
 |\cos(u-iw)|\le e^{Cw^2}\cos u\quad (|u|\le1).
\end{equation}
For \(|w|\le1\) use \(\sinh^2 w\le2w^2\), and for larger \(w\)
use \(\cosh w\le e^{w^2/2}\), increasing \(C\) as needed.

Choose an even smooth \(V\) equal to \(-\log\cos t\) for \(|t|\le1\),
with \(1\le V''\le C\) and bounded derivatives of every order at least
two. One can smoothly interpolate \(V''\) between \(\sec^2 t\) and \(1\)
before \(|t|=\pi/2\), then integrate twice. Choose a smooth bounded odd
\(b\) equal to \(\tan t\) on \([-1,1]\), with bounded derivatives.
Define
\begin{equation}\label{central}
 Z(P)=(2\pi)^{-k/2}\int_{\R^k}e^{-\sum_j V((B^\T g)_j)}\dd g .
\end{equation}
Use \(\langle\cdot\rangle\) for the associated probability law and
\(z=B^\T g\) under this law. For a set \(S\) of distinct column labels put
\[
 C_S(P)=\left\langle\prod_{j\in S}\ii b(z_j)\right\rangle,\qquad
 W_S(P)=\frac{Z(P)}{Z_*(p)}C_S(P).
\]
All these definitions have their evident values at \(k=0\), with
\(C_\varnothing=1\).

\subsection*{Concentration and finite Gaussian approximations}
Suppose that \(\mu\) has density proportional to \(e^{-U}\) in a
Euclidean space, with \(cI\preceq U''\preceq CI\) and \(c>0\). Here \(\preceq\)
is the positive semidefinite order. For a \(d\)-Lipschitz function \(F\),
\begin{equation}\label{concentration}
 \E_\mu e^{s(F-\E_\mu F)}\le e^{C_c s^2d^2}.
\end{equation}
We give a finite-dimensional proof, since we will use the same
approximations for the expansion in Section~\ref{sec:exp}.

For a standard Gaussian vector \(\xi\) and a smooth scalar function
of polynomial growth with derivatives of polynomial growth we use
\[
 \norm{F(\xi)-\E F(\xi)}_{L^q}
 \le C\sqrt q\,\big\|\norm{\nabla F(\xi)}\big\|_{L^q},\qquad q\ge2.
\]
Indeed rotate \(\xi\) to an independent copy through angle \(\pi/2\).
The difference of the function values is the integral of its derivative
along the rotation. Position and velocity are independent standard
Gaussians at each angle. Conditioning and then using Minkowski proves
the moment bound. Jensen applied to the exponential gives the Gaussian
case of \eqref{concentration} with constant \(\pi^2/8\), first for
smooth Lipschitz functions and then by convolution.

Take \(0<\epsilon<1/C\) and start at \(g_0=0\). Use independent
standard normal vectors \(\xi_i\) in the updates
\[
 g_{i+1}=g_i-\epsilon\nabla U(g_i)+\sqrt{2\epsilon}\,\xi_{i+1}.
\]
The deterministic map contracts by \(1-c\epsilon\). Thus \(g_m\)
as a function of all the increments has Lipschitz constant at most
\((2\epsilon\sum_{\ell\ge0}(1-c\epsilon)^{2\ell})^{1/2}\le\sqrt{2/c}\),
uniformly in \(m\). In particular the centered bound holds at each
finite step.

We verify convergence as \(\epsilon\downarrow0\) and
\(m\epsilon\to\infty\) for each fixed potential and dimension. Let
\(T_\epsilon\) be the transition operator and \(w(x,y)\) the joint
density of an input with law \(\mu\) and its one-step output. For
\(\Delta=y-x\), the Gaussian density gives
\begin{align*}
 \log\frac{w(x,y)}{w(y,x)}
 &= U(y)-U(x)-\tfrac12\Delta\cdot(\nabla U(x)+\nabla U(y))\\
 &\quad+\tfrac\epsilon4\big(\norm{\nabla U(y)}^2-\norm{\nabla U(x)}^2\big).
\end{align*}
Its absolute value is at most
\(C_U(\norm\Delta^2+\epsilon\norm\Delta(1+\norm x+\norm y))\).
For \(1\)-Lipschitz \(F\), symmetrize the integral of \(F(y)-F(x)\)
against \(w\), and use \(|a-b|\le(a+b)|\log(a/b)|\) for \(a,b>0\).
Under \(w\) each fixed moment norm of \(\Delta\) is \(O_U(\sqrt\epsilon)\),
since \(\mu\) has Gaussian tails and \(\nabla U\) has linear growth.
It follows that
\[
 \left|\mu T_\epsilon F-\mu F\right|\le C_U\epsilon^{3/2}.
\]
Since \(T_\epsilon^i F\) has Lipschitz constant at most
\((1-c\epsilon)^i\), telescoping this estimate and coupling the
starting points give
\[
 |\E F(g_m)-\mu F|
 \le (1-c\epsilon)^m\E_\mu\norm g+C_U\sqrt\epsilon/c .
\]
The constants \(C_U\) enter only this limit. The dimension-free
centered bound passes to \(\mu\) by truncation. The same bound at
finite steps and convergence of the first moments give uniform
integrability for all fixed polynomial growth observables along the
limit. For an even potential the finite-step laws are symmetric, so
linear functionals already have mean zero at every step.

\section{A finite expansion with a uniform remainder}\label{sec:exp}
We give some details on this point because taking a Taylor polynomial of
the whole integral before taking its logarithm can introduce an error
growing exponentially in \(k\).

Change variables by \(\sqrt u\) in \eqref{central}. For a standard
Gaussian \(g\) let \(y=B^\T g\), and put
\[
 f_s(x)=e^{x^2/2-V(\sqrt{1-s}\,x)},\quad l_s=\log f_s,\qquad
 a(s)=(1-s)^{-1/2}e^{-s/2}.
\]
Then
\[
 Z(P)=u^{k/2}\E\prod_j f_p(y_j),\qquad
 Z_*(p)=u^{k/2}a(p)^N.
\]
For \(0\le t\le1\) let \(s=tp\), replace \(y\) by
\(y=\sqrt t\, B^\T g\), and denote by \(\E_t\) expectation after
multiplying the Gaussian density by \(\prod_j f_s(y_j)\) and normalizing.
At \(t=1\) this is the central law in the coordinates
\(z=\sqrt u\,y\). Define the symmetric matrix
\[
 K(t)=\E_t\{l_s'(y)l_s'(y)^\T+\operatorname{diag}(l_s''(y))\},
\]
where scalar functions on vectors act coordinatewise.

\begin{lemma}[Uniform truncation]\label{lem:exp}
Let \(1\le d\le L\) be an integer and \(0<p\le L^{-128}\).
For any of the functions
\[
 \log\E\prod_j f_s(y_j)-N\log a(s),\qquad
 \E_t\prod_{j\in S}\ii b(\sqrt{1-s}\,y_j),\qquad K(t)_{ab},
\]
write \(T_d\) for its Taylor polynomial in \(t\) at zero through
degree \(d\). For all sufficiently large \(N\) and \(0\le t\le1\),
each function differs from its \(T_d(t)\) by at most
\[
       N^2 L^{24(d+1)} p^{(d+1)/2} t^{d+1}.
\]
The threshold for \(N\) can depend on a fixed bound for \(|S|\)
and the choices of \(V,b\). It is uniform in the frame, \(k\) and \(d\).
\end{lemma}

For fixed \(\delta>0\), the assumption \(p\le L^{-128}\) holds
eventually for \(k\le N^{1-\delta}\). In that range a sufficiently
large fixed \(d=d(A,\delta)\) makes the bound \(O(N^{-A})\).
We keep the dependence on \(d\) for Section~\ref{sec:quant}.

\begin{proof}
\noindent\emph{Reduction to expectations.}
Write \(\tau=\sqrt t\) and \(s=\tau^2p\). For \(0\le\lambda\le1\)
use the potential
\[
 U(g)=\tfrac12\norm g^2-\lambda\sum_j l_s((\tau B^\T g)_j).
\]
Its Hessian lies between \((1-ts)I\) and \(CI\), since
\(l_s''\le s\) and \(|l_s''|\le C\). Write \(\E_{\lambda,t}\)
for the corresponding expectation. Differentiation in \(\lambda\)
and integration give the identity
\[
 \log\E\prod_j f_s(y_j)=
      \int_0^1\sum_j \E_{\lambda,t} l_s(y_j)\dd\lambda.
\]
The Hessian bound supplies a Gaussian majorant in fixed dimension.
Thus it suffices to approximate expectations of scalar functions
\(\phi_s\) of a bounded number of coordinates. These functions are
\(l_s\), the indicated products of insertions, and the two terms
in an entry of \(K\). Uniformly in \(s\le1/2\), each grows at most
quadratically, with gradient of at most linear growth.

\smallskip\noindent\emph{Polynomial recursion.}
Project the finite updates of Section~\ref{sec:pre} by \(\tau B^\T\).
Starting at zero gives
\begin{equation}\label{eq:diff}
 y_{i+1}=(1-\epsilon)y_i+\epsilon\lambda\tau^2P l_s'(y_i)
                         +\tau\sqrt{2\epsilon}\,B^\T\xi_{i+1}.
\end{equation}
For the rest of this proof \(y_i\) denotes the whole vector at step
\(i\). Put \(\widehat y_i=\sum_{j=0}^d\tau^{2j+1}Y_{j,i}\).
Define it by the same recursion with \(y_i\) replaced by
\(\widehat y_i\) and \(l_{\tau^2p}'(\widehat y_i)\) replaced by its
formal polynomial through degree \(2d-1\) in \(\tau\).
The scalar germ of the drift is
\[
 l_s'(x)=\sum_{a,h} c_{ah}s^a x^h,\qquad
 h\ge1\ \text{odd},\quad 2a+h\ge3,\quad |c_{ah}|\le C^{a+h+1}.
\]
Indeed it is analytic near zero, odd in \(x\), and \(l_0''(0)=0\).
Each \(Y_{j,i}\) is an odd polynomial in the finitely many independent
normals, and it is independent of the value at which \(\tau\) is
evaluated.

\smallskip\noindent\emph{Moments at the required orders.}
Use \(D_\xi\) for the ordinary derivative with respect to all Gaussian
inputs up to the given step, with Euclidean norms on both spaces.
For \(n=2j+1\) and \(L\le q\le L^4/n\) we claim, uniformly in the
step and in \(\epsilon,\lambda\),
\begin{equation}\label{eq:coef}
 \begin{aligned}
 \big\|\norm{D_\xi Y_{j,i}}_{\op}\big\|_{L^q}
       &\le L^{8n-4}p^{j/2},\\
 \big\|\norm{Y_{j,i}}_\infty\big\|_{L^q}
       &\le L^{8n-4}p^{(j+1)/2}.
 \end{aligned}
\end{equation}
For \(j=0\), the linear recursion has derivative norm at most
\(\sqrt{2\epsilon\sum_{\ell\ge0}(1-\epsilon)^{2\ell}}\le\sqrt2\)
and row norms at most \(\sqrt{2p}\).
The Gaussian moment bound and \(N^{1/q}\le e\) give the second estimate.

For \(j>0\) unfold the linear part of \eqref{eq:diff}.
The weights \(\epsilon(1-\epsilon)^\ell\) sum to at most one.
Apart from \(\lambda c_{ah}\), each term at an earlier step is
\[
 P\left(p^a\prod_{\ell=1}^h Y_{j_\ell,i'}\right),\qquad
 n_\ell=2j_\ell+1,\qquad 2+2a+\sum_\ell n_\ell=n ,
\]
with coordinatewise multiplication. In the derivative put the
operator norm on the differentiated factor and sup norms on the
others. In H\"older's inequality give factor \(\ell\) order
\(q_\ell=q(\sum_b n_b)/n_\ell\). Then
\(q_\ell\ge L\) and \(q_\ell n_\ell\le qn\le L^4\).
All lower-order estimates therefore apply, even on the longest branch.
The resulting power of \(p\) in the derivative is
\[
 a+\tfrac12\sum_\ell j_\ell+\tfrac{h-1}{2}
   =\tfrac j2+\tfrac{2a+h-3}{4}\ge\tfrac j2 .
\]
The outer \(P\) has operator norm one and row norms \(\sqrt p\).
For an individual output coordinate its derivative thus has the
extra factor \(\sqrt p\). Since that coordinate is centered by
oddness, the Gaussian gradient bound followed by the maximum over
coordinates costs at most \(C N^{1/q}\sqrt q\le L^3\).

Here is an explicit count of the losses in this induction.
The child estimates contribute \(L^{8(n-2-2a)-4h}\). For large \(N\),
there are at most \(L^4\) choices of \((a,h)\), at most
\(L^{2(h-1)}\) ordered splits for each choice, and at most \(L^2\)
positions for the derivative. Also \(|c_{ah}|\le L^{a+h+1}\).
Including the \(L^3\) just allowed, the total is at most the maximum
over the choices of
\[
 L^{8(n-2-2a)-4h+4+2(h-1)+2+a+h+1+3}
      =L^{8n-8-15a-h}\le L^{8n-4}.
\]
Minkowski in the earlier steps completes the induction.

\smallskip\noindent\emph{Substitution and scalar remainders.}
Give \(s\) weight two and each scalar coordinate weight one.
For the drift truncate at weighted degree \(b_0=2d-1\), and for
any \(\phi_s\) at \(b_0=2d+1\). The pointwise remainder is bounded by
\[
 C^{b_0+1}\left(\sqrt s+\sum_\ell |x_\ell|\right)^{b_0+1}.
\]
For the odd drift the exponent can be increased to \(2d+1\)
with the corresponding constant \(C^{2d+1}\). To see this, use
the convergent series on a smaller fixed polydisc. On its complement
\(\sqrt s+\sum |x_\ell|\) is bounded below by a positive constant,
so polynomial growth of the function and geometric coefficient
bounds for the retained terms suffice. This argument uses no
high derivatives of the cutoffs away from zero.

By \eqref{eq:coef}, for \(2\le q\le L^2\),
\[
 \big\|\norm{\widehat y_i}_\infty\big\|_{L^q}
 \le \tau\sqrt p\,L^4\sum_{j=0}^d(L^{16}\sqrt p)^j
 \le 2\tau\sqrt p\,L^4.
\]
Here one may raise \(q\) to \(L\), since \(2d+1\le 3L\).
The scalar remainders in \(L^2\) therefore cost at most
\((L^5\tau\sqrt p)^b\), with \(b=2d+1\) for the drift and
\(b=2d+2\) for an observable.

There are also discarded terms in the substituted polynomial. For a
term of degree \(m=2a+\sum_{\ell=1}^h n_\ell\) in \(\tau\), the
\(L^2\) norm of its coefficient, before its scalar constant, is at most
\[
 L^{8m}p^{\,a+\sum_\ell(n_\ell+1)/4}
       = L^{8m}p^{\,m/4+(2a+h)/4}.
\]
Use H\"older with order \(2h\le 4d+2\) when \(h>0\).
For fixed \(m\ge1\) the sum of the scalar constants in absolute
value is at most \(C^m\), by ordered compositions of \(m-2a\),
the bounded number of coordinate choices, and analyticity at zero.
Thus we can use \(L^{9m}\) in place of \(L^{8m}\) after summation.
The discarded degrees start at \(b\), and \(L^9p^{1/4}\le1/2\).
For the drift \(2a+h\ge3\). Summing the geometric bound, including
the scalar remainder above, gives these coordinatewise
\(L^2\) bounds,
\[
 \begin{array}{ll}
  \tau^{2d+1} L^{10(2d+1)}p^{(d+1)/2}
      &\text{for the drift residual }R_i,\\
  \tau^{2d+2} L^{10(2d+2)}p^{(d+1)/2}
      &\text{for the observable residual.}
 \end{array}
\]
Here \(R_i=l_s'(\widehat y_i)-
 [l_{\tau^2p}'(\widehat y_i)]_{\le 2d-1}\). In the second line we
retain the full substituted polynomial through degree \(2d+1\).

\smallskip\noindent\emph{Comparison and identification of coefficients.}
Both vectors in \eqref{eq:diff} and its truncation lie in the range
of \(P\). On this space the derivative of the deterministic update
is the restriction of
\[
 I-\epsilon\big(I-\lambda tP\operatorname{diag}(l_s''(y))P\big).
\]
Its norm is at most \(1-\epsilon(1-ts)\) for our choice of step.
Using the same increments, the random terms cancel. Hence
\[
 \norm{y_{i+1}-\widehat y_{i+1}}
 \le (1-\epsilon/2)\norm{y_i-\widehat y_i}
                +\epsilon t\norm{P R_i}.
\]
Summing and using the vector \(L^2\) norm gives
\[
 \big\|\norm{y_i-\widehat y_i}\big\|_{L^2}
 \le 2\sqrt N\,\tau^{2d+3} L^{10(2d+1)}p^{(d+1)/2}.
\]
Every exact coordinate has \(L^2\) norm \(O(\tau\sqrt p)\)
by the finite-step Lipschitz estimate and symmetry. The mean value
theorem and Cauchy--Schwarz now bound the change in each observable
by a constant times the last display.

Taking expectations removes odd powers of \(\tau\). Integrate in
\(\lambda\) for the logarithm and sum at most \(N\) terms.
The elementary Taylor tail of \(N\log a(s)\) is \(O(Ns^{d+1})\).
The polynomials at each finite step have degree at most \(d\) in
\(t\). After extracting \(t^{d+1}p^{(d+1)/2}\), the error is at most
\[
 C\big(N^{3/2}\tau L^{20d+10}+N L^{20d+20}+N\big)
      \le N^2L^{24(d+1)} .
\]

Finally fix \(N,d\) and pass to the limit of Section~\ref{sec:pre}.
The exact expectations converge at each \(t\), also after the
\(\lambda\)-integration by the uniform second moment bounds.
At any \(d+1\) distinct points of \([0,1]\) the approximating
polynomials are bounded. Interpolation thus gives a subsequence
converging coefficientwise to a polynomial of degree at most \(d\).
It satisfies the same error bound at every \(t\). For fixed \(N\)
the original functions are smooth in \(\tau\) near zero by Gaussian
domination and are even. The error \(O(t^{d+1})\) uniquely identifies
the limit as their Taylor polynomial in \(t\). This avoids any
interchange of differentiation and the update limit.
\end{proof}

\subsection*{The coefficients}
All series identities that follow are identities of Taylor coefficients.
At zero we may replace \(e^{-V(x)}\) by \(\cos x\) and \(b(x)\) by
\(\tan x\). For a standard scalar normal \(G\), completing the square
gives, in this formal sense,
\begin{align}
 \frac{\E f_s(\sqrt s\,G+w)}{a(s)}
  &=e^{w^2/(2(1-s))}\cos(w/\sqrt{1-s}),\label{even}\\
 \frac{\E [f_s(x)\ii b(\sqrt{1-s}\,x)]_{x=\sqrt s\,G+w}}{a(s)}
  &=\ii e^{w^2/(2(1-s))}\sin(w/\sqrt{1-s}).\label{odd}
\end{align}
Call their derivatives of order \(j\) at \(w=0\)
\(\beta_j(s)\) and \(\chi_j(s)\), respectively. Thus
\[
 \beta_0=1,\quad\beta_2=0,\quad\beta_4=-2/(1-s)^2,\qquad
 \chi_1=\ii/\sqrt{1-s}.
\]
In particular an active unmarked vertex has even degree at least
four. A marked vertex has odd degree at least one.

For the marked series use the untilted expectation
\(a(s)^{-N}\E[\prod_j f_s(y_j)\prod_{a\in S}\ii b(\sqrt{1-s}\,y_a)]\),
which equals \(W_S(P)\) at \(t=1\).
Its Taylor coefficients are sums over loopless multigraphs on
column labels with marked labels \(S\).
If \(m_{ab}\) is the number of edges between \(a<b\), the weight is
\begin{equation}\label{graphs}
 \prod_{a<b}\frac{(tR_{ab})^{m_{ab}}}{m_{ab}!}
 \prod_{a\notin S}\beta_{\deg a}(tp)
 \prod_{a\in S}\chi_{\deg a}(tp).
\end{equation}
Indeed Wick's formula first contracts the diagonal covariance \(tpI\)
as in \eqref{even}--\eqref{odd}. Applying
\(\exp(\sum_{a<b} tR_{ab}\partial_a\partial_b)\) gives
\eqref{graphs}. Isolated unmarked vertices have weight one.
For the first quantity in Lemma~\ref{lem:exp} take the formal
logarithm for \(S=\varnothing\). For the second, divide the marked
series by the unmarked series. To fix the normalization of the
covariance derivative, write \(f(y)=\prod_i f_s(y_i)\) and introduce
the formal series for a symmetric matrix \(A\),
\[
 \mathcal H(t,A)=a(s)^{-N}
 \left[\exp\left(\tfrac{s}{2}\Delta+
       \tfrac{t}{2}\sum_{i,j} A_{ij}\partial_i\partial_j\right)
        f(y)\right]_{y=0},\qquad s=tp .
\]
For \(A=R\) the covariance is \(tP\). The differential operators
commute and \(f^{-1}\nabla^2 f=l_s'(y)l_s'(y)^\T+
\operatorname{diag}l_s''(y)\). Differentiation at fixed \(t,s\)
therefore gives, for every symmetric \(D'\),
\[
 [x]\log\mathcal H(t,R+xD')=\tfrac t2\tr(D'K(t)),\qquad
 [t^j]\tr(D'K(t))=2[t^{j+1}x]\log\mathcal H(t,R+xD').
\]
This holds for singular \(P\) by formal Gaussian contraction.
The shift by one comes from placing \(xD'\) inside \(tA\).
Each loop in a graph for \(\mathcal H\) has the factor \(1/2\)
from the diagonal part of the operator, in addition to the usual
multiplicity factorial.

A useful simplification follows directly from
\eqref{even}--\eqref{odd}. Each derivative of order \(a\) is its
value at zero scalar parameter times \((1-s)^{-a/2}\).
Thus a graph with \(e\) edges, including any loops, has all its
\(t\)-dependence in \((t/(1-tp))^e\). The same is true of a product
of graphs with \(e\) edges in total. For \(j\ge e\ge1\),
\[
 [t^j]\left(\frac{t}{1-tp}\right)^e=\binom{j-1}{e-1}p^{j-e}.
\]

In a logarithm the union of the active edges must be connected.
For two marked vertices in the quotient every component must meet a
mark, and parity forces the two marks to lie in one component.
To verify both assertions, give every edge variable its own
indeterminate and set all variables outside a prospective support
to zero. The series factorizes over components, so the logarithm
adds and every unmarked component cancels in the quotient.
In products of coefficients sharing a label, degrees add. Thus the
same lower degree bounds continue to hold. For fixed order there
are only finitely many graph shapes. Their weights are sums over
distinct assignments of the free labels, with constants depending
only on the shape and the order. Restrictions of distinctness may
also be removed by inclusion-exclusion, identifying vertices.
An ordinary edge becoming a loop then gives zero because \(R_{aa}=0\).

\section{Bounds for the central integral on arbitrary frames}
We need estimates uniform even when the off-diagonal entries are much
larger than on a typical prefix.

\begin{lemma}[Graph sums]\label{lem:graph}
Give each of the \(e\) edges of a connected multigraph an orientation
and a real \(N\times N\) matrix \(A\), possibly different on different
edges. Let \(S\) be the sum of the products of the edge entries
over all assignments of the free labels, allowing coincidences.
A directed edge from \(i\) to \(j\) uses its entry \(A_{a_i a_j}\).
A loop counts twice toward degree. Suppose \(0<\rho\le1\), \(0\le m\le\rho\).
Every matrix has operator norm at most one, entries of absolute value
at most \(m\), and satisfies
\[
 \max\left\{\max_i\sum_j |A_{ij}|^2,\max_j\sum_i |A_{ij}|^2\right\}\le\rho,
 \qquad \max\left\{\sum_{ij}|A_{ij}|^4,\sum_i|A_{ii}|^2\right\}\le U_0.
\]
If all free vertices have even degree at least four, then
\[
 |S|\le
 \begin{cases}
  U_0\,\rho^{\max(0,(e-4)/4)},&\text{all vertices free},\\
  m\,\rho^{(e-1)/4},&\text{two fixed vertices of odd degree}.
 \end{cases}
\]
In the second case these are the only fixed vertices.
\end{lemma}

\begin{proof}
Reversing an edge transposes its matrix. For a tree on \(v\) vertices
with one label fixed, use squared entry weights \(|A_{ij}|^2\).
Summing from the leaves costs at most \(\rho^{v-1}\).
For an unrooted tree with an extra edge and \(v\ge2\), the sum is at
most \(U_0\rho^{v-2}\). Indeed remove leaves, and on the remaining
cycle of length \(h\ge2\) take the trace of a product of squared
entry matrices. Two have Hilbert--Schmidt norm at most \(\sqrt{U_0}\)
and the others have operator norm at most \(\rho\) by their absolute
row and column sums. For a loop the diagonal bound gives
\(U_0\rho^{v-1}\).

First consider the all-free case on \(v\ge2\) vertices with two
edge-disjoint spanning trees. Since \(e\ge2v\), augment each tree
by a different unused edge. Bounding other entries by \(\rho\) and
applying Cauchy--Schwarz to the augmented trees gives
\(U_0\rho^{e-v-2}\), which suffices. For one vertex there are at least
two loops. Use the diagonal square sums on two and the entry bound
on the others.

In the case of two fixed vertices suppose every nonempty set of free
vertices has at least four outgoing edges. Identify the fixed vertices
to a root. A partition into \(b\) nonempty parts has at least
\(2(b-1)\) crossing edges by counting the nonroot parts. The
Nash-Williams--Tutte theorem~\cite{NW,Tutte} gives two edge-disjoint
spanning trees. With \(v\) free vertices, \(e\ge2v+1\).
Keep the original prescribed label on each edge incident with the
root. The rooted tree estimate remains valid by leaf removal.
Using \(m\) on one extra edge and \(\rho\) on the rest gives
\(m\rho^{e-v-1}\) by Cauchy--Schwarz, as required. This also works
when \(v=0\), with empty trees.

\smallskip\noindent\emph{Reduction at a cut of size two.}
In every remaining case there is a nonempty proper subset of the
\emph{whole} vertex set consisting only of free vertices and having
exactly two outgoing edges. When two labels are fixed this subset
may contain all the free vertices. For the all-free case use the
partition with fewer than \(2(b-1)\) crossing edges supplied by
the same theorem. A part has cut size less than four, hence two
by parity and connectivity. In the case with fixed vertices the
same parity argument applies directly to the failing free set.
Choose an inclusion-minimal such set. Write \(v\) for its size
and \(s\ge2v-1\) for the number of internal edges. The induced graph
has two edge-disjoint spanning trees. In fact, for a partition into
\(b\ge2\) parts, each part has at least four outgoing edges in the
original graph. Subtract the two external edges and divide by two
to obtain at least \(2b-1\) internal crossing edges.

Let \(F_{ij}\) be the sum of the internal product with the two
attachment vertices fixed at labels \(i,j\). If they coincide,
take \(F_{ij}=0\) for \(i\ne j\). Rooting both trees at the first
attachment and using \(m\) on one unused edge bounds each absolute
row sum by \(m\rho^{s-v}\). Reversing the roles bounds the column
sums, so \(\norm F_{\op}\le m\rho^{s-v}\).
For \(v\ge2\) assign the extra edge to the second tree in
Cauchy--Schwarz. The first rooted sum is at most \(\rho^{v-1}\).
After summing the second over the root label it is bounded by
\(U_0\rho^{v-2}\). Thus
\[
 \norm F_{\Frob}^2\le\sum_i\left(\sum_j|F_{ij}|\right)^2
 \le U_0\rho^{(v-1)+(v-2)+2(s-2v+1)}
 = U_0\rho^{2s-2v-1}.
\]
For \(v=1\) the diagonal product of \(s\) loops gives
\(\norm F_{\Frob}^2\le U_0\rho^{2s-2}\).
Both bounds imply \(\norm F_{\Frob}^2\le U_0\rho^{(s-1)/2}\),
using \(s\ge2v-1\) and \(v\ge2\) in the first case.

Let \(A,B'\) be the two incident matrices, oriented along the passage
through the set. Remove the set and its incident edges, inserting one
edge with matrix
\[
 G=\rho^{-(s+1)/4} A F B'.
\]
The factor \(\rho^{-(s+1)/4}\norm F_{\op}\) is at most one, since
\(m\le\rho\) and \(s-v+1\ge(s+1)/4\). This proves the operator,
row and column bounds. Each entry is at most
\(\rho^{1-(s+1)/4}m\rho^{s-v}\le m\).
Moreover \(\norm G_{\Frob}^2\le U_0/\rho\), and
\[
 \sum_i|G_{ii}|^2\le
 \rho^{1-(s+1)/2}\norm{FB'}_{\Frob}^2\le U_0,\qquad
 \sum_{ij}|G_{ij}|^4\le \rho^2\norm G_{\Frob}^2\le U_0 .
\]
The diagonal bound covers coincident outside attachments. The graph
remains connected and every outside degree is preserved. The original
sum equals \(\rho^{(s+1)/4}\) times the new sum, with \(s+1\) fewer
edges. Induction on the edge count proves both assertions, without a
multiplicative loss per reduction.
\end{proof}

At fixed order we use \(\rho=1\). For a common matrix \(A\) with
bounded operator norm we may rescale it, at a cost depending only
on the order and the norm bound. Thus the all-free estimate is
\(O_e(U(A))\) and the two-label estimate is \(O_e(\max|A_{ij}|)\),
where \(U(A)=\sum_{ij}|A_{ij}|^4+\sum_i|A_{ii}|^2\).
Section~\ref{sec:quant} will use the full power of \(\rho\).

\begin{proposition}\label{prop:frame}
For all prefixes of height \(k\le J\),
\begin{align}
 |\log (Z(P)/Z_*(p))|&\le C T+N^{-10},\label{univ}\\
 |C_{\{a,b\}}(P)|&\le C m_\infty+N^{-10}\quad(a\ne b).\label{pair}
\end{align}
If \(\cM\) is a matching of column labels, and \(|d_{ab}|\le1\) on it,
then
\begin{equation}\label{drift}
 \left|\sum_{ab\in\cM}d_{ab}
 \left(\langle b(z_a)b(z_b)\rangle-P_{ab}/u\right)\right|
 \le C\left(T+\sum_{ab\in\cM}d_{ab}^2\right)+N^{-10}.
\end{equation}
\end{proposition}
\begin{proof}
Choose \(d\) in Lemma~\ref{lem:exp} so that individual errors are at most \(N^{-20}\).
For \eqref{univ} and \eqref{pair} apply Lemma~\ref{lem:graph} to
the connected sums just described with \(A=R\). Identification of
two different fixed labels is omitted.

For \eqref{drift}, let \(D_{ab}=D_{ba}=d_{ab}/2\) on the matching
and zero elsewhere. In the variables at \(t=1\), put \(h=l_p'(y)\).
Gaussian integration by parts gives
\[
 \E_1 yy^\T=P+PK(1)P,\qquad \E_1 yh^\T=PK(1).
\]
Since \(y-h=\sqrt u\,V'(\sqrt u\,y)\), contracting the second moment
of \(y-h\) against \(D\) gives
\[
 \tr(DP)+\tr(D'K(1)),\qquad D'=(I-P)D(I-P).
\]
Here the diagonal term in \(K\) disappears against \(D\).
Replacing \(V'\) by \(b\) costs \(O(N^2e^{-c/p})\) by
\eqref{concentration}, since each coordinate of \(z\) has Lipschitz
constant \(\sqrt p\) and mean zero.

Use the coefficient identity of Section~\ref{sec:exp} for this \(D'\).
For \(0\le j\le d\), the coefficient to bound is
\(2[t^{j+1}x]\log\mathcal H(t,R+xD')\).
A graph with \(e\) edges has one distinguished edge and \(e-1\)
ordinary ones, with \(e\le j+1\) and scalar power \(p^{j+1-e}\).
An \(a\)-fold loop has divisor \(2^a a!\).
Extracting the coefficient of \(x\) by interpolation sums all
placements of the distinguished edge with their multiplicities.
In particular one must allow \(d+1\) edges when truncating \(K\)
at degree \(d\).
For \(|x|\le1\) the matrix \(A=R+xD'\) has operator norm at
most two. Since \(\norm{D'}_{\op}\le 1\) and
\(\norm{D'}_{\Frob}\le\norm D_{\Frob}\), we have
\(U(A)\le C(T+\norm D_{\Frob}^2)\). Apply Lemma~\ref{lem:graph}
and interpolate the bounded-degree polynomial on \([-1,1]\).
The entrywise truncation errors cost at most \(N^{-20}N\norm D_{\Frob}\).
Dividing by \(u\) and using \(\norm D_{\Frob}^2=\sum d_{ab}^2/2\)
proves \eqref{drift}.
\end{proof}

\subsection*{A small ball bound for independent signs}
We use the rank-one geometric Brascamp--Lieb inequality
\cite[Proposition~2.8]{BCCT}. If \(a_j\) are unit vectors in \(\R^d\),
\(p_j>0\), and \(\sum_j p_j a_ja_j^\T=I_d\), then
\begin{equation}\label{eq:bl}
 \int_{\R^d}\prod_j f_j(a_j\cdot x)^{p_j}\dd x
 \le\prod_j\left(\int_{\R} f_j\right)^{p_j}
\end{equation}
for nonnegative integrable functions. The same inequality holds for
standard Gaussian expectations by inserting Gaussian densities.

\begin{lemma}[Simultaneous approximation modulo \(\pi\)]\label{lem:smallball}
There exist absolute \(b_0,c>0\) with the following property.
Suppose \(U\) is a real \(m\times k\) matrix,
\[
 \tfrac14 r^2 I_m\preceq UU^\T\preceq 40 r^2 I_m,\qquad
 \max_j\norm{U_{:j}}\le b_0\min(r,1)
\]
for \(r>0\), where \(\preceq\) denotes the positive semidefinite order.
For a uniform sign vector \(v\in\{-1,1\}^k\), any fixed \(z_0\in\R^m\)
and sufficiently large \(m\),
\[
 \PP\{\dist(Uv+z_0,\pi\Z^m)\le b_0\min(r,1)\sqrt m\}\le e^{-cm}.
\]
\end{lemma}
\begin{proof}
Put \(D=(UU^\T)^{-1/2}U\), with columns \(d_j\), and set
\(\sigma=b_0\min(r,1)\), \(\tau=\sigma/r\). Thus \(DD^\T=I_m\) and
\(\norm{d_j}\le2\tau\). The density of \(Dv+\tau g\), with
\(g\) an independent standard Gaussian in \(\R^m\), is bounded by \(C^m\).
Indeed its Fourier bound, apart from \((2\pi)^{-m}\), is
\[
 \int_{\R^m}e^{-\tau^2\norm{\theta}^2/2}
                  \prod_j|\cos(d_j\cdot\theta)|\dd\theta .
\]
Omit zero columns. Apply \eqref{eq:bl} with \(a_j=d_j/\norm{d_j}\)
and \(p_j=\norm{d_j}^2\). Each one-dimensional integral is bounded by
\[
 \frac{1}{\sqrt{p_j}}\int_\R |\cos u|^{1/p_j}
             e^{-\tau^2u^2/(2p_j)}\dd u\le C .
\]
The Gaussian periodization is bounded by an absolute constant because
\(\tau^2/p_j\ge1/4\). The cosine integral on a period is at most
\(\sqrt{2\pi p_j}\). This proves the density bound.

If \(\norm{Uv-z}\le\sigma\sqrt m\), then \(Dv\) lies within
\(2\tau\sqrt m\) of \((UU^\T)^{-1/2}z\). Independently,
\(\norm{g}\le 2\sqrt m\) with probability at least \(3/4\).
The volume bound for a Euclidean ball therefore gives
\(\sup_z\PP(\norm{Uv-z}\le\sigma\sqrt m)\le(C\tau)^m\).
Also \(\PP(\norm{Uv}>C_1 r\sqrt m)\le e^{-m}\) for an absolute \(C_1\),
by the scalar sign tail bound on a \(1/2\)-net of size \(5^m\).
There are at most \((C(1+r))^m\) lattice points within
\((C_1r+\sigma)\sqrt m\) of \(z_0\), by placing disjoint cubes of side
\(\pi\) about them. A union bound costs at most \((C b_0)^m+e^{-m}\).
Choose \(b_0\) sufficiently small.
\end{proof}

\section{Covering the large Fourier values}\label{sec:cover}
Set \(B_0=100JL\) and \(h=A\sqrt{B_0/N}\) for a sufficiently large
absolute constant \(A\). Here \(h=o(1)\).
\begin{proposition}\label{prop:cover}
Let \(L\le m\le J\) be an integer. There is a deterministic list of
at most \(\exp(CkmL)\) sets \(E\subseteq\{-1,1\}^k\), each of uniform
probability at most \(e^{-cm}\), such that at least one of the following
holds for every sign matrix \(H\).
\begin{enumerate}
\item The set \(\{\Psi_H\le B_0\}\) on \(\cT_k\) is covered by at most
\(\exp(CmL^4)\) balls of radius \(2h\).
\item Some listed set contains at least half the columns of \(H\).
\end{enumerate}
\end{proposition}
\begin{proof}
Use a product grid of mesh at most \(N^{-3}\) in \([-\pi,\pi)^k\)
with \(O(N^3)\) points per coordinate. Let \(T_0\) consist of grid
points with \(\Psi_H\le2B_0\). The gradient bound \(N\sqrt k\)
permits an error \(\sqrt k N^{-3}\) in covering the desired set.
For the difference \(v\) of two points of \(T_0\), shifted by any
\(\lambda\in\Lambda_k\), we have
\[
 \sum_j\dist(c_j\cdot v,\pi\Z)^2\le32 B_0
\]
by the triangle inequality and \(\dist(t,\pi\Z)\le(\pi/2)|\sin t|\).
Enumerate all matrices \(U\) of \(m\) such rows using the
\emph{whole} grid and shifts with coordinates bounded by \(8\pi\).
Include
\[
 E_U=\{x:\dist(Ux,\pi\Z^m)^2\le64 m B_0/N\}
\]
whenever it has uniform probability at most \(e^{-cm}\), for \(c\)
small enough in the arguments below. The list has the stated size.
If all rows arise from \(T_0\), at least half the columns lie in
\(E_U\). Assume throughout that the second conclusion fails.

\smallskip\noindent\emph{Reducing coordinate differences.}
Starting with no selected coordinates, partition \(T_0\) into bins
of width at most \(h/(8m)\) in the selected coordinates.
If two points of one part differ in another coordinate by distance at
least \(h\) modulo \(\pi/2\), record this difference and select that
coordinate. If there are \(m\) steps, the resulting matrix \(U\)
has pivots \(i_1,\ldots,i_m\) with
\(\dist(U_{\ell i_\ell},(\pi/2)\Z)\ge h\) and
\(|U_{\ell i_j}|\le h/(8m)\) for \(j<\ell\).
With the other signs fixed, determine the pivot signs backwards.
For each test with distance at most \(h/2\) there is at most one
choice of the current sign, since the centers are separated by at
least \(2h\) modulo \(\pi\) and earlier signs can shift them by
at most \(h/8\). Membership in \(E_U\) permits at most
\(256m/A^2\le m/100\) failures. There are at most
\(\sum_{a\le m/100}\binom ma2^a\le 2^m e^{-cm}\) choices, a
contradiction.

This gives at most \(\exp(CmL)\) parts. In each part lift the points
by multiples of \(\pi/2\) in each coordinate to within \(h\) of
a representative in sup norm. Split once more by the parity of the
sum of lift indices. In each resulting family the coordinate
diameter is at most \(2h\), all differences use allowed shifts, and
the lifted family projects back to a common translate of the
original part. Each coordinate alphabet has size polynomial in \(N\).

\smallskip\noindent\emph{A packing observation.}
Fix a sufficiently small absolute \(\rho>0\) and put
\(a_0=\rho/\sqrt m\).
Any subset of a lifted family separated in sup norm by at least
\(a_0\) has size at most \(\exp(Cm L^2)\).
Here are the details. Say that a coordinate set with two prescribed
values at distance at least \(a_0\) in each coordinate is realized
if every binary choice of these exact values occurs in the projection.
If a separated family has size \(s\ge2\), count ordered pairs of
different points. There are at most \(N^C\) choices of a
witnessing coordinate and two ordered values. One choice witnesses at
least \(s(s-1)/N^C\) ordered pairs. Each of its two disjoint fibers
therefore has size at least \(s/N^{C'}\),
with the chosen values at distance at least \(a_0\). The number of
realized prescriptions, including the empty one, is at least the sum
of the numbers in the two fibers. Indeed prescriptions in either
fiber persist and any common one can also be enlarged by the
chosen pair. No prescription in a fiber already uses that coordinate.
Iteration gives at least \(2^{\lfloor\log s/(C L)\rfloor}\)
prescriptions. If no set of size \(m\) is realized, their number is
at most \(\exp(C'mL)\). This proves the asserted packing bound unless
a set of \(m\) coordinates is realized.

In the latter case let \(d_j\in[a_0,2h]\) be the gaps on these
coordinates. We construct \(m\) tests whose restrictions to them
are block diagonal. Group the gaps into dyadic classes
\([d,2d)\), \(d=2^\ell a_0\), \(\ell\ge0\). In each class take full blocks of size \(s_d\), the smallest
power of two at least \((\rho/(8d))^2\), with minimum one.
Then the total number left
over is at most \(\sum_{\ell\ge0}2m/(64\cdot4^\ell)=m/24\).
On each full block prescribe the rows of a Sylvester sign matrix
of order \(s_d\), multiplying column \(j\) by \(d_j\).
These are differences of realized points, by using opposite choices
on the block and equal choices elsewhere on the selected coordinates.
Use only a fixed small fraction of the rows in each Sylvester
matrix, so that its column norms meet Lemma~\ref{lem:smallball}.
Specifically, for a large fixed \(K\) retain
\(s'_d=\lfloor s_d/K\rfloor\) rows, padding all unused tests by
zero. Since \(h=o(1)\), the minimum \(s_d\) tends to infinity.
The retained matrix \(U'\), restricted to the \(m\) selected signs,
has \(m'\ge m/(3K)\) rows. Its Gram eigenvalues on a block lie
between \(s_d d^2\) and \(4s_d d^2\), hence between
\(r^2\) and \(8r^2\), where \(r=\rho/8\).
The column norms are at most \(2\sqrt{2/K}\,r\).
Fix the other signs, which supply an arbitrary translate.
Choose \(K\) so that \(2\sqrt{2/K}\le b_0\) for the constant in
Lemma~\ref{lem:smallball}, then \(N\) large, so that
\(8\sqrt{m B_0/N}\le b_0 r\sqrt{m'}\).
The \(m-m'\) padded tests give zero distance, but the threshold in
\(E_U\) still uses all \(m\) tests.
The lemma gives probability at most \(e^{-cm'}\le e^{-c'm}\),
a contradiction. This proves the packing observation.
Using a maximal separated subset now partitions each lifted family
into at most \(\exp(Cm L^2)\) sets of coordinate diameter
\(2\rho/\sqrt m\).

\smallskip\noindent\emph{Euclidean refinement.}
In one such set, let \(r\ge h\). Any \(r\)-separated subset of a
ball of radius \(2r\) has size at most \(\exp(Cm L^3)\). Otherwise,
writing \(z\) for the points relative to the center, choose
successively \(m\) differences \(v_i\) with
\[
 r\le\norm{v_i}\le4r,\quad |v_i\cdot v_j|\le r^2/(2m)\ (j<i),
 \qquad \norm{v_i}_\infty\le b_0\min(r,1)/\sqrt m .
\]
For \(r\ge1\) the coordinate bound follows by taking \(2\rho<b_0\).
For \(r<1\) round each coordinate of \(z\) to a nearest multiple
of \(b_0 r/(2\sqrt m)\). There are at most \(C m\) nonzero rounded
coordinates and at most polynomially many choices in each.
Also bin \(z\cdot v_j\) for \(j<i\) on \([-8r^2,8r^2]\) with bin
width \(r^2/(2m)\). The number of patterns is \(\exp(O(mL))\).
Two points with equal patterns provide the next difference, using
the whole separated set afresh each time.
The resulting \(U\) has Gram eigenvalues between \(r^2/2\) and
\(20r^2\) by the absolute off-diagonal row sums.
Lemma~\ref{lem:smallball} gives a contradiction since
\(8\sqrt{B_0/N}\le b_0\min(r,1)\) for sufficiently large \(A\).
Halve covering radii by maximal separated sets from a ball of
radius \(2^\ell h\) containing the part down to \(h\), in \(O(L)\)
levels. This and the grid error give the stated cover.
\end{proof}

\section{Weighted integrals on a subspace}\label{sec:slice}
Write \(V_k=A_k Z_*(p_k)\) for the scalar normalization at step \(k\).
In addition to the linear tilt \(x\cdot v\), use a matching
\(\cM\) and the tilt \(\sum_{ab\in\cM}d_{ab}x_ax_b\). Denote
the latter extension count by \(R_H^{\cM}(d)\). A matching consists
of disjoint unordered pairs. Write \(|d|^2=\sum_{ab\in\cM}d_{ab}^2\).
Fix small constants \(\gamma,\sigma>0\) in that order.
Call a subspace \(W\subseteq\R^k\) admissible if
\begin{equation}\label{eq:sparse}
 \norm{\Pi_W B_{:,S}}_{\op}^2\le \gamma \qquad(|S|\le \sigma N),
\end{equation}
where \(\Pi_W\) is orthogonal projection.
All constants below can be chosen independently of \(\sigma\),
for \(N\) sufficiently large depending on \(\sigma\). Choose
\(\gamma\) small enough for both exponential moment bounds, here
and in Proposition~\ref{prop:local}, before choosing \(\sigma\)
in Lemma~\ref{lem:sparse}.
An acceptable matrix at level \(m\) has the cover in
Proposition~\ref{prop:cover}, an admissible subspace of codimension
less than \(m\), and \(T\le m\).

\begin{proposition}\label{prop:slice}
For an acceptable matrix at level \(m\) one has
\begin{align}
 R_H(v)/V_k&\le\exp(D_m+C\norm v^2),\label{eq:linear}\\
 R_H^{\cM}(d)/V_k&\le
 \exp\left(D_m+C|d|^2-u^{-1}\sum_{ab\in\cM}d_{ab}P_{ab}\right),
 \quad \max|d_{ab}|\le d_0,\label{eq:quadratic}
\end{align}
where \(D_m=CmL^4\) and \(d_0>0\) is a small absolute constant.
\end{proposition}

\begin{proof}
\noindent\emph{Pointwise bounds.}
Use on \(\R^N\) the even function
\[
 U_d(y)=\sum_j V(y_j)+\sum_{ab\in\cM}d_{ab}b(y_a)b(y_b).
\]
Its Hessian lies between \(I/2\) and \(CI\), by the matching property.
Use \(d=0\) for the linear estimate. There is a smooth
\(\pi\)-periodic version \(\Phi_d\) in each coordinate, a sum of
functions of blocks of size one or two, agreeing blockwise with
\(U_d\) near zero, with bounded block derivatives and comparable to
\(\sum_j\sin^2 y_j\). For either Fourier integrand at phases \(y\)
the absolute value is bounded by
\begin{equation}\label{eq:periodic}
 e^{C|d|^2-\Phi_d(y)}\quad\text{or}\quad
 e^{C\norm v^2-\Phi_0(y)}
\end{equation}
respectively. To construct it, take a smooth even cutoff equal to
one for \(|y|\le1/4\) and zero for \(|y|\ge1/2\) in a period
centered at zero. Interpolate with this cutoff between \(V(y)\)
near zero and \(\sin^2 y/4\) away from zero, and multiply \(b\)
by the cutoff in each pair term. The resulting single-site
function \(\phi\) satisfies \(e^{-\phi(y)}\ge|\cos y|\).
The linear claim follows from \(\cos^2 y+\sinh^2 v\) and boundedness
of \(\phi\), as in \eqref{eq:tilt}. The Fourier factor for a pair is
\[
 \cosh d\,\cos y_a\cos y_b-\sinh d\,\sin y_a\sin y_b.
\]
On the support where both cutoffs are nonzero, factor out the cosines
and use \(\log(1-x)\le-x\). The error from multiplying the tangent
product by the cutoffs is at most \(C|d|\sum_{j=a,b}(1-\text{cutoff}_j)\).
It is absorbed by the slack \(V-\phi\) there for small \(d_0\).
If one cutoff vanishes there is a fixed additive gap between
\(e^{-\phi}\) and \(|\cos|\) on that coordinate, which absorbs the
perturbation. Fourier inversion for the matching has the same
normalization as \eqref{eq:fourier} since the lattice sign is unchanged.

\smallskip\noindent\emph{Comparison on a slice.}
The region \(\Psi_H>B_0\) can be discarded at cost
\(e^{-cB_0}\) after normalization and removal of the tilt cost.
For precision here one can use the bound
\(\Phi_d\ge\frac18\sum\sin^2 y_j\) by reducing \(d_0\).
Indeed \(\operatorname{vol}(\cT_k)/G_k\le e^{JL}\),
\(|\log Z_*|\le C J^2/N\), and the linear drift in
\eqref{eq:quadratic} has size at most \(C J\).

Lift a covering ball to Euclidean space and slice by translates
of \(W\). On a closed section meeting \(\Psi_H\le B_0\), minimize
\(\Phi_d(H^\T\theta)\) over the section at \(\theta_0\).
Write \(s_j\in[-\pi/2,\pi/2]\) for its reduced phases.
Then \(\norm s^2\le CB_0\) and \(\Phi_d(s)\ge c_1\norm s^2\).
At \(\theta=\theta_0+g/\sqrt N\) in the section let \(y=B^\T g\).
We have \(g\in W,\ \norm y^2\le16Nh^2=o(N)\) and
\(\nabla\Phi_d(s)\cdot y\ge0\) by the directional derivative.

We give the comparison explicitly to retain the full scalar factor
\(Z_*\). Choose a sufficiently small constant \(a>0\).
A block is exceptional if \(\norm{s_{\rm block}}>a\) or
\(\norm{y_{\rm block}}>a\). For a nonexceptional block,
Taylor expansion, writing \(U\) for its block function, gives
\[
 U(s+y)-U(s)-\nabla U(s)\cdot y
 \ge U(y)+s\cdot(\nabla U(y)-U''(0)y)-Ca\norm s^2.
\]
Indeed the second derivative in \(s\) of the left side is bounded
by \(Ca\) on the indicated region. Replace the odd vector function
in parentheses by a smooth odd cutoff \(F(y)\) agreeing on
\(\norm y\le a\) and vanishing for \(\norm y\ge2a\), with Lipschitz
constant \(Ca\). On an exceptional block the left side with the
periodic potential is at least \(-C\norm y^2\), by the global
second derivative bound. Since
\(|s\cdot F(y)|\le Ca(\norm s^2+\norm y^2)\), summing gives
\begin{equation}\label{eq:slicelower}
 \Phi_d(s+y)\ge c_1\norm s^2/2+ U_d(y)+s\cdot F(y)
             -C\sum_{\text{exceptional blocks}}\norm{y_{\rm block}}^2 .
\end{equation}
Here \(F\) is applied blockwise and the small \(a\) has been fixed.

Let the reference measure on \(W\) have density proportional to
\(e^{-U_d(B^\T g)}\). It satisfies \eqref{concentration} with
uniform constants. The term \(s\cdot F(B^\T g)\) is odd and
\(Ca\norm s\)-Lipschitz, so its exponential cost at any fixed
multiplier, say three, is \(e^{C'a^2\norm s^2}\).
The union \(S_0\) of the blocks with large \(s\) has size
\(O_a(\norm s^2)=o(N)\). The norm of \(y\) on this set is
\(\sqrt\gamma\)-Lipschitz, and its second moment is
\(O(p|S_0|)\) by \eqref{concentration} on the single coordinates.
The blocks with large \(y\) contribute at most four times the square of
\[
 F_a(g)=\max_{\mathcal I:\,|\cup\mathcal I|\le\sigma N}
  \left(\sum_{D\in\mathcal I}(\norm{y_D}-a/2)_+^2\right)^{1/2},
\]
where \(\mathcal I\) ranges over collections of blocks. Indeed the
large blocks have total size at most \(2\norm y^2/a^2=o(N)\) on
the section. This maximum is also \(\sqrt\gamma\)-Lipschitz by
\eqref{eq:sparse}, and \(\E F_a^2\le CNe^{-c_a/p}=o(1)\).
For either nonnegative Lipschitz function \(F_0\),
\eqref{concentration} implies
\(\E e^{C_2 F_0^2}\le C_3 e^{2C_2(\E F_0)^2}\) by integrating the
tail, for any required fixed \(C_2\) if \(\gamma\) is small enough.
Thus H\"older's inequality in \eqref{eq:slicelower} costs at most
\(C\exp(C'a^2\norm s^2+C_a p\norm s^2)\) beyond the reference
integral, absorbed by the constant term in \eqref{eq:slicelower}
after choosing \(a\) small and then \(N\) large.

Write \(d'=\operatorname{codim}W\). The reference integral on \(W\),
normalized by \((2\pi)^{-\dim W/2}\), is at most \(C^{d'}\) times
the similarly normalized integral on the full space. To see this,
integrate over \(W^\perp\) using the upper Hessian bound and the
tangent linear term, which can only increase the Gaussian integral.
Projection of the ball onto \(W^\perp\) has volume at most
\((4h)^{d'}\), so the loss after division by \(G_k\) is at most
\(\exp(C(1+d')L)\).
Finally the full integral equals
\[
 Z(P)\left\langle\exp\left(-\sum_{ab\in\cM}
                 d_{ab}b(z_a)b(z_b)\right)\right\rangle .
\]
The exponent is \(C|d|\)-Lipschitz, by disjointness. Apply
\eqref{concentration}, \eqref{drift}, and \eqref{univ}. Since
\(T\le m\), multiplying by the number of balls proves
Proposition~\ref{prop:slice}. At height zero the sign moment
bounds are immediate.
\end{proof}

\section{Successive bounds on exceptional prefixes}\label{sec:transfer}
Let \(\nu_k\) be counting measure on \(\cB_k(N,2)\) divided by
\(\prod_{i=0}^{k-1}V_i\). The empty prefix has mass one.
We will prove both linear and matching estimates
\eqref{eq:linear}--\eqref{eq:quadratic} successively with a smaller
common loss \(D\) replacing \(D_m\). At the initial stage every
matrix is allowed, and \(D=CJL\) suffices. Indeed one may ignore
orthogonality, use the independent sign exponential moments, and
absorb \(\sum|d_{ab}P_{ab}|/u=O(J)\) into \(D\).

\subsection*{Summing over extensions}
For a property \(\mathcal P\) of prefixes, let \(\nu_k^{\mathcal P}\)
be the restriction to paths having \(\mathcal P\) at every height
through \(k\). Suppose that for every prefix \(H\) with \(\mathcal P\)
at height \(i<J\),
\begin{equation}\label{eq:potential}
 R_H(v)/V_i\le\exp(D+C\norm v^2)\qquad(v\in\R^N).
\end{equation}
For arbitrary vectors \(v_i\) depending only on the preceding rows
\(x_1,\ldots,x_{i-1}\), backward summation gives
\begin{equation}\label{eq:mgf}
 \int\exp\left\{\sum_{i=1}^k
      (x_i\cdot v_i-C\norm{v_i}^2)\right\}\dd\nu_k^{\mathcal P}
 \le e^{kD}.
\end{equation}
For the last row drop the test at height \(k\) and use
\eqref{eq:potential} on its predecessor, then iterate.

We also need an estimate on paths which fail a test. If
\(\nu_j\{H:H\text{ fails }\mathcal P\}\le b'\) at each terminal
height \(j\le J\), then
\begin{equation}\label{eq:last}
 (\nu_k-\nu_k^{\mathcal P})(\cB_k(N,2))
 \le J b'\exp(CJL+JD).
\end{equation}
Split by the \emph{last} failing height \(j\). When \(j<k\)
the first extension costs at most \(2^N/V_j\le e^{CJL}\). Every
later one starts from a passing prefix and costs at most \(e^D\).
This also bounds the term \(j=k\).

\begin{lemma}[Column entropy]\label{lem:entropy}
Suppose \eqref{eq:potential} holds for \(\mathcal P,D,C\).
Let \(\mathcal F\) be a nonempty family in the support of
\(\nu_k^{\mathcal P}\). Under the uniform law on \(\mathcal F\)
let \(\mu_j\) be the law of column \(j\) and let \(\pi_k\) be
uniform on \(\{-1,1\}^k\). With relative entropy in natural units,
\[
 \log\nu_k(\mathcal F)+\frac1{4C}
       \sum_{j=1}^N\Ent(\mu_j\Vert\pi_k)\le kD .
\]
\end{lemma}
\begin{proof}
Let \(b_i\) be the conditional mean of row \(x_i\) given all earlier
rows under this uniform law. In \eqref{eq:mgf} take
\(v_i=b_i/(2C)\), extending by zero off the histories in the family.
Restrict the integral to \(\mathcal F\) and apply Jensen's inequality.
This gives the displayed bound with the entropy sum replaced by
\(\sum_i\E_{\mathcal F}\norm{b_i}^2\).

For each column apply the entropy chain rule along its entries.
A sign with mean \(a\) has relative entropy from the uniform sign
at most \(a^2\), by \(\log(1\pm a)\le\pm a\) and continuity.
The conditional mean given just the past of that column is the
conditional expectation of \(b_{ij}\) given that past. Jensen's
inequality for the square therefore bounds the entropy sum by
\(\sum_i\E_{\mathcal F}\norm{b_i}^2\). No independence among the
columns under the uniform law on the family is required.
\end{proof}

\begin{lemma}[Sparse projections]\label{lem:sparse}
Assume \eqref{eq:potential} and let \(1\le a\le k\).
Under \(\nu_k^{\mathcal P}\) the mass for which no admissible
subspace of codimension less than \(a\) exists is at most
\(\exp(kD-caN)\) for sufficiently small fixed \(\sigma\).
\end{lemma}
\begin{proof}
Starting from the full space, failure allows us to select
orthonormal \(u_1,\ldots,u_a\) and unit vectors \(w_1,\ldots,w_a\)
each supported on at most \(\sigma N\) columns with
\(u_j^\T H w_j>\sqrt{\gamma N}\). At each step use
\eqref{eq:sparse} on the orthogonal complement of the previous
\(u_j\)'s. Approximate the frame by a net of actual orthonormal
frames within \(\sqrt\gamma/8\) in each vector. This costs at most
\(\exp(C_\gamma ak)\) by taking a product net of half that mesh
on the sphere and retaining one frame in each occupied cell.
Net the \(w_j\)'s on their individual supports at the same accuracy.
The log size of this second net is at most
\(C_\gamma a\sigma N\log(e/\sigma)\), by the binomial bound for
supports and the sphere covering bound. Since \(\norm H_{\op}=\sqrt N\),
some net choice gives \(\sum_j u_j^\T Hw_j\ge a\sqrt{\gamma N}/2\).

For this fixed choice set \(v_i=t\sum_{j=1}^a u_{j,i} w_j\).
Then \(\sum_i\norm{v_i}^2=t^2 a\) by orthonormality. Optimizing
in \eqref{eq:mgf} gives mass at most
\(\exp(kD-c_\gamma aN)\) for the indicated lower bound.
First choose \(\sigma\) small and then \(N\) large, using \(k=o(N)\),
to absorb both net costs.
\end{proof}

\begin{lemma}[Large column correlations]\label{lem:match}
Suppose the matching estimate \eqref{eq:quadratic} holds on
\(\mathcal P\) with loss \(D\). For \(L\le m\le J\) and \(k\le J\),
\[
 \nu_k^{\mathcal P}\{T>m\}\le
 \exp\{kD-cNm/((J/N)^2 L)\}.
\]
\end{lemma}
\begin{proof}
For two columns \(a,b\) put \(S_i(a,b)=\sum_{\ell\le i}x_{\ell a}x_{\ell b}\).
At step \(i+1\) the matching estimate bounds the exponential moment
of matching sums of
\[
 S_{i+1}(a,b)-(1-1/(Nu_i))S_i(a,b).
\]
Iterate by backward summation as in \eqref{eq:mgf}. The deterministic
multipliers \(1-1/(Nu_i)\) lie in \([0,1]\). Thus for a fixed
matching of size \(r\), any signs \(\epsilon_{ab}\) and \(0\le t\le d_0\),
\[
 \int e^{t\sum\epsilon_{ab}S_k(a,b)}\dd\nu_k^\mathcal P
 \le e^{kD+Ckt^2r}.
\]
Taking \(t=cNw/J\) for \(w\le J/N\) bounds the mass where each
\(\epsilon_{ab}P_{ab}\ge w\) by
\(\exp(kD-cr N^2w^2/J)\).

Write \(p_*=J/N\). Entries up to \(w_0=\sqrt J L/N\) contribute
at most \(N^2 w_0^4=p_*^2 L^4=o(1)\) to \(T\).
If \(T>m\), some dyadic interval \([w,2w)\) starting at \(w_0\)
contains at least \(c m/(w^4L)\) unordered pairs in absolute value.
Their maximum graph degree is at most \(p_*/w^2\), since
\(\sum_b P_{ab}^2=p\). Greedy deletion gives a matching of size
\(r\ge c'm/(p_*w^2L)\).
The log number of signed matchings of size \(r\) is \(O(r L)\),
absorbed because \(N^2 w^2/J\ge L^2\). A union over sizes and the
\(O(L)\) intervals gives the claim.
\end{proof}

\subsection*{Iteration}
Let \(m_0=J,\ \rho=J L^7/N\) and
\(m_i=\lceil L+J\rho^i\rceil\) for \(i\ge1\).
Stop at a fixed integer \(b_*>2/\delta\), so \(m_{b_*}=O(L)\).
Let \(\mathcal P_0\) hold everywhere and let \(\mathcal P_i\)
for \(i\ge1\) mean acceptability at level \(m_i\). At each height
\(k\le J\) we claim
\begin{equation}\label{eq:iteration}
 (\nu_k-\nu_k^{\mathcal P_i})(\cB_k(N,2))\le e^{-c_i m_i N}.
\end{equation}
At the preceding level the loss \(D\le C m_{i-1} L^4\) satisfies
\(JD=o(m_i N)\) by the choice of \(\rho\).
Work first in \(\nu_k^{\mathcal P_{i-1}}\). For a fixed listed \(E\)
in Proposition~\ref{prop:cover} with \(m=m_i\), apply
Lemma~\ref{lem:entropy} to the family having half or more of its
columns in \(E\). If nonempty, its column laws satisfy
\[
 \sum_j\Ent(\mu_j\Vert\pi_k)\ge
 \sum_j(\mu_j(E)\log(1/\pi_k(E))-\log2)\ge c' m_i N
\]
by grouping \(E,E^c\). The list has log size \(O(km_iL)=o(m_iN)\).
The other two tests follow from Lemmas~\ref{lem:sparse}
and~\ref{lem:match}, with \(a=m_i\) in the former. If \(k<m_i\)
the zero space suffices for the subspace test. Take \(\sigma\)
small enough for the common constant in the linear bounds.
Adding back the preceding exceptional mass proves a terminal
bound \(e^{-c'_i m_i N}\) by induction, starting with zero removed
mass. Apply \eqref{eq:last} with the new loss \(C m_i L^4\) from
Proposition~\ref{prop:slice}. This proves \eqref{eq:iteration},
since \(JL+Jm_i L^4=o(m_iN)\).

\subsection*{Regularity}
Choose \(r_0>0\) small enough that \(r_0<1/4,\ r_0^2<\sigma\).
Set \(\eta=(1-e^{-2r_0^2})/4\). A prefix is regular if the
whole space is admissible, \(T\le m_{b_*}\), and
\begin{equation}\label{eq:decay}
 \left|\sum_{j=1}^N\cos(2c_j\cdot\theta)
       -N\prod_{i=1}^k\cos(2\theta_i)\right|\le \eta N
       \qquad(\theta\in[-\pi/4,\pi/4]^k).
\end{equation}

\begin{proposition}[Exceptional count]\label{prop:regular}
For \(1\le k\le J\),
\[
 \nu_k\{H:\text{some prefix through }k\text{ is irregular}\}
 \le e^{-cN}.
\]
\end{proposition}
\begin{proof}
By \eqref{eq:iteration} we may work on paths passing
\(\mathcal P_{b_*}\) at all heights. These paths satisfy the
bound on \(T\) and their loss \(D'=C m_{b_*} L^4\) obeys \(JD'=o(N)\).
At terminal height \(k\) the first regularity condition follows
outside mass \(e^{-cN}\) from Lemma~\ref{lem:sparse} with \(a=1\),
since \(JD'=o(N)\).

For \eqref{eq:decay}, fix \(\theta\) and put \(Y_i=\sum_{a\le i}\theta_a x_a\)
and \(Z_i=\sum_j\cos(2Y_{i,j})\), so \(Z_0=N\).
Set \(a_i=\cos(2\theta_i)\), \(b_i=\sin(2\theta_i)\).
The identity \(Z_i=a_iZ_{i-1}-b_i x_i\cdot\sin(2Y_{i-1})\)
gives \(Z_k-N\prod_i a_i=\sum_i x_i\cdot w_i\), where
\[
 w_i=-b_i\Big(\prod_{\ell>i}a_\ell\Big)\sin(2Y_{i-1}),\qquad
 \sum_i\norm{w_i}^2\le N\sum_i(1-a_i^2)\prod_{\ell>i}a_\ell^2\le N .
\]
These vectors depend only on earlier rows. Taking \(v_i=t w_i\)
in \eqref{eq:mgf} with either sign of \(t\) bounds the mass at
deviation \(\eta N/2\) by \(2e^{kD'-c\eta^2N}\).
The difference in \eqref{eq:decay} is \(4N\sqrt k\)-Lipschitz.
A product grid of mesh \(N^{-3}\) costs \(\exp(O(kL))\).
This proves the assertion at the terminal height. For a failure
at an earlier height \(j\) in the restricted measure, summing
the remaining rows costs at most \(\exp((k-j)D')\). A union
bound proves the result.
\end{proof}

\begin{proposition}[Local calculation on regular prefixes]\label{prop:local}
For regular \(H\), for each fixed bound on \(|S|\), and any fixed
\(A>0\),
\begin{equation}\label{eq:local}
 \frac{1}{V_k}\sum_{x:\,Hx=0}\prod_{j\in S}x_j
      = W_S(P)+O_A(N^{-A}),
 \qquad
 \frac{R_H(0)}{V_k}=\frac{Z(P)}{Z_*(p)}(1+O_A(N^{-A})).
\end{equation}
The sums here and below are over sign vectors.
\end{proposition}
\begin{proof}
In Fourier inversion replace the cosine for each marked column by
\(\ii\sin\). The same lattice signs apply. A fundamental domain
consists of \([-\pi/4,\pi/4)^k\) and its translate by
\(\pi e_1/2\). On these two parts
\(2\Psi_H=N\mp\sum_j\cos(2c_j\cdot\theta)\) in the coordinates
of the first cube. There
\(0\le\prod_i\cos(2\theta_i)\le e^{-2\norm\theta^2}\), so
\eqref{eq:decay} gives \(\Psi_H\ge cN\) on the translate and
on the first cube outside the ball of radius \(r_0\).
Omitting finitely many cosine factors costs only a constant in
the bound by \(e^{-\Psi_H/2}\).
Since \(JL=o(N)\) and \(Z(P)\ge e^{-Ck}\) by \(V''\le C\),
this region costs \(O(e^{-c'N})\) relative to \(Z(P)\).

In the ball set \(g=\sqrt N\theta,\ z=B^\T g\).
When all \(|z_j|\le1\), the signed integrand is precisely the
central one with insertions. Elsewhere in the ball the absolute
integrand is at most
\[
 C_{|S|}\exp\left(-\sum_j V(z_j)+C\sum_{|z_j|>1}z_j^2\right),
\]
since \(V(z)\le C z^2\). Denote the central probability measure by
\(\mu\) and put
\[
 \mathcal D=\{\norm g\le r_0\sqrt N\},\qquad
 E=\{\max_j |z_j|>1\},\qquad
 D(g)=\sum_{|z_j|>1}z_j^2 .
\]
On \(\mathcal D\), \(\sum_j z_j^2=\norm g^2\le r_0^2N<\sigma N\).
Thus at most \(\sigma N\) indices occur in \(D(g)\), and
\(D(g)\le4F_1(g)^2\) there, using singleton blocks in
Section~\ref{sec:slice}. With \(\gamma\) chosen small enough for the
fixed multiplier \(8C\), we have
\[
 \E_\mu[\one_{\mathcal D}e^{2CD(g)}]
 \le \E_\mu e^{8C F_1(g)^2}\le C'.
\]
The restriction to \(\mathcal D\) is essential. For example at
\(k=1\) we have \(D(g)=g^2\) when \(|g|>\sqrt N\), and a continuation
with \(V''=1\) eventually gives a divergent unrestricted moment for
\(C>1/4\). By \eqref{concentration} and Cauchy--Schwarz,
\[
 \mu(E)\le CNe^{-c/p},\qquad
 \E_\mu[\one_{\mathcal D\cap E}e^{CD(g)}]
       \le C'\sqrt N\,e^{-c/(2p)} .
\]
Also \(\mu(\mathcal D^c)=O(e^{-c'N})\) by \eqref{concentration}
and \(\E_\mu\norm g^2=O(k)\).
These errors are relative to the positive unmarked integral \(Z(P)\).
On regular prefixes both \(Z(P)/Z_*(p)\) and its reciprocal are at most
\(e^{CL}\) by \eqref{univ}. This proves the multiplicative estimate
for the count and the additive estimate for the signed sum, which
may vanish.
\end{proof}

\section{Column tails under the uniform law}\label{sec:tails}
Write \(z_k=\nu_k(\cB_k(N,2))\).
For \(N\) sufficiently large all \(z_k\) are positive, and
\(z_k\ge e^{-CkL}\). Indeed \(z_0=1\) and
\[
 z_{k+1}\ge e^{-C_0 L}(z_k-e^{-cN})
\]
by Propositions~\ref{prop:regular} and~\ref{prop:local}.
Induct with \(C>C_0\) using \(JL=o(N)\).
Let \(\E_k,\PP_k\) refer to the uniform law at height \(k\).
The probability of an irregular prefix is \(O(e^{-c'N})\).
This holds also after any fixed permutation of the rows.
Moreover the contribution of an irregular \(H\) under \(\E_k\) to
an extension divided by \(V_k\), even with insertions of signs,
is \(O(e^{-c''N})\) by \(2^N/V_k\le e^{CJL}\).

\begin{lemma}\label{lem:maximum}
Uniformly for \(1\le k\le J\),
\[
 \PP_k\left\{m_\infty>\frac{\sqrt{k}\,L}{N}\right\}
 \le e^{-cL^2}.
\]
\end{lemma}
\begin{proof}
For a fixed pair \(a,b\) write \(X_i=x_{ia}x_{ib}\) and
\(S=\sum_i X_i\). Condition on all rows except row \(i\).
The removed row is uniform among the extensions of those rows.
Their projection has off-diagonal maximum at most \(m_\infty+1/N\).
By \eqref{pair} and \eqref{eq:local} the conditional mean of
\(X_i\) is bounded in absolute value by \(C(m_\infty+1/N)\)
except on an event of probability \(O(e^{-cN})\).
This last bound holds because we may move row \(i\) to the end.

Here are details of the moment estimate. For \(q=\lceil c_0 L^2\rceil\), with \(c_0\) small,
put \(U=\max_{a<b}\norm{S}_{L^{2q}(\PP_k)}\), so
\(\norm{m_\infty}_{L^{2q}}\le N^{1/q}U/N\).
In \(\E_k S^{2q}=\sum_i\E_k X_i S^{2q-1}\) replace
\(S^{2q-1}\) by \((S-X_i)^{2q-1}\). The total error is at most
\(2qk(U+1)^{2q-2}\) by the mean value theorem.
Condition as above and use H\"older to get
\[
 U^{2q}\le 2qk(U+1)^{2q-2}
       +C(k/N)(U+1)^{2q}+O(k^{2q}e^{-cN}).
\]
If \(U>4q\), division by \(U^{2q-2}\) and absorption give
\(U\le C\sqrt{qk}\). The case \(k\le L^2\) is immediate by \(|S|\le k\),
and for \(k>L^2\) both \(4q\) and \(C\sqrt{qk}\) are then at most
\(\sqrt{k} L/2\). Markov's inequality and a union over pairs prove
the lemma.
\end{proof}

It follows that outside an event of probability \(e^{-c L^2}\)
the matrix is regular and
\begin{equation}\label{eq:typ}
 X_{ab}=\sqrt N P_{ab}\quad(a\ne b),\qquad
 \max|X_{ab}|\le\sqrt p\,L,\qquad T\le p^2 L^4 .
\end{equation}
We call these matrices typical. In particular
\(q_k=z_{k+1}/z_k=1+o(1)\) uniformly by \eqref{univ} and
\eqref{eq:local}. Here and below we use the same estimates at
\(k=0\) by direct evaluation. Atypical matrices contribute less
than any inverse power of \(N\) to normalized extension averages
with any fixed polynomial number of bounded sign insertions and
polynomially bounded multipliers. For the regular but atypical
ones this follows from their probability and the \(e^{CL}\)
extension bound, and for the irregular ones from the preceding
exponential bound.

\section{Row deletion and the averaged expansion}\label{sec:mom}
All moments in this section have fixed degree. We compare the variables
\(X_{ab}\) of \eqref{eq:typ} with independent centered normals
\(G_{ab}=G_{ba}\), indexed by unordered pairs, of variance \(pu\).
Write \(\mathcal G_p\) for expectation under this comparison law.
We need accuracy of order \(N^{-1}\) up to logarithms for even
moments. Accuracy of order \(N^{-1/2}\) alone would leave a growing
error in the product.

Two exact identities illustrate the parity distinction. For
distinct labels, column permutation symmetry gives
\[
 \E_k X_{12}^2=\frac{Npu}{N-1},\qquad
 \E_k X_{12}X_{23}X_{31}=
     \frac{N^{3/2}pu(1-2p)}{(N-1)(N-2)}.
\]
Indeed \(\tr R^2=Npu\) and \(\tr R^3=Npu(1-2p)\) by the spectrum
of \(P\). The zero diagonal of \(R\) leaves only distinct labels
in both traces. In particular the odd moment can carry a factor
\(N^{-1/2}\) even though its Gaussian counterpart is zero.

\subsection*{A polynomial on the typical set}
Let \(D\) be a large fixed integer. Write \(\mathcal W_S(X;p)\)
for the sum in \eqref{graphs} over at most \(D\) edges, at \(t=1\),
using \(R_{ab}=X_{ab}/\sqrt N\). In particular all scalar coefficients
are evaluated at \(s=p\). For every fixed \(A\), if \(D=D(A,\delta)\)
is sufficiently large, then on typical matrices
\begin{equation}\label{poly}
 W_S(P)=\mathcal W_S(X;p)+O(N^{-A}).
\end{equation}
Here the size of \(S\) is bounded by any fixed constant. We detail
why formal exponentiation is permitted in this step.
A shape with \(v\) free active vertices and \(e\) edges, and
\(h=|S|\) fixed marked vertices, satisfies \(2e\ge4v+h\).
On the typical set, the sum of absolute values for the shape is at most
\begin{equation}\label{weight}
 C_D N^{v-e/2}p^{e/2} L^e\le C_D N^{-h/4} p^{e/2} L^e .
\end{equation}
This includes the shapes in the formal logarithm and quotient
since degrees add at coinciding labels. A scalar Taylor term
of order \(j\) from \(\beta,\chi\) contributes a further \(p^j\)
up to a fixed factor. Thus the degree \(i\) coefficient in \(t\)
of the logarithm or quotient is bounded by
\(C_D(\sqrt p L)^i\) for \(1\le i\le D\).
The logarithm has zero constant term. Apply Lemma~\ref{lem:exp},
exponentiate this bounded polynomial in the logarithm and multiply
by the quotient polynomial. Discarding terms of total degree \(>D\)
costs \(O_D((\sqrt p L)^{D+1})\), for example by bounding the
power series of the exponential of the finite polynomial after
scaling \(t\) by \(1/(\sqrt p L)\). The formal product is precisely
\eqref{graphs}. Retaining the full scalar coefficients for \(e\le D\)
changes it by the same order, by \eqref{even}--\eqref{odd} and
\eqref{weight}. This proves \eqref{poly}. We take \(A\ge 6\)
and \(D\) also large enough that \(p^{\lfloor D/2\rfloor}\le N^{-4}\).

\subsection*{Comparison averages}
For any monomial \(F\) of fixed degree \(f\) in fixed off-diagonal
entries, we have
\begin{align}
 \mathcal G_p(F\mathcal W_\varnothing)
   &=Q(p)\mathcal G_p F+O_F(N^{-1}) &&(f\ {\rm even}),\label{normal0}\\
 \sqrt N\,\mathcal G_p(F\mathcal W_{\{a,b\}})
   &=-u^{-1}Q(p)\mathcal G_p(FG_{ab})+O_F(N^{-1})
                                      &&(f\ {\rm odd}).\label{normal2}
\end{align}
Here the argument \(G\) is understood on the left.
For the opposite parities both left sides are \(O_F(N^{-1/2})\).
In \eqref{normal0}, terms with \(e>2v\) either have odd total
degree and vanish or cost \(O_F(N^{-1})\), by the count of labels
and bounded Gaussian moments. In \eqref{normal2} the corresponding
threshold is \(e=2v+1\). In either leading term a coincidence
between a free label and a fixed label in \(F\) costs \(O_F(1/N)\).
We may use \(N^v\) in place of the number of injective assignments
avoiding the prescribed labels, at the same cost. In the second
formula the two marks must have degree one and must be joined to each
other. Otherwise one incident Gaussian occurs just once. Their
factor after scaling is \(\chi_1^2 G_{ab}=-G_{ab}/u\).
The remaining free vertices all have degree four and every
unordered pair used must have even multiplicity.

Such a connected component is either two vertices joined by four
edges or a cycle of length \(j\ge3\) with doubled edges.
The two-vertex contribution is
\[
 \frac{\beta_4(p)^2\,3(pu)^2}{2!\,4!}=\frac{p^2}{4u^2}.
\]
For \(j\ge3\) there are \(j!/(2j)\) undirected cycles on \(j\)
labels. Division by \(j!\), together with the edge factorials,
gives \((\beta_4(p)pu/2)^j/(2j)=(-p/u)^j/(2j)\).
Summing disjoint components exponentiates the connected series,
since a collection of \(a\) identical components has divisor \(a!\).
Hence the free factor is
\begin{equation}\label{eq:cycles}
 \exp\left(\sum_{j\ge2}\frac{(-p/u)^j}{2j}\right)
  =\exp\left(\tfrac12\log u+\tfrac p{2u}\right)=Q(p).
\end{equation}
The fixed edge cutoff omits only \(O_D(p^{\lfloor D/2\rfloor})\)
in this calculation, by absolute convergence for \(p/u\le1/2\).
This proves the two formulas.

\begin{lemma}[Uniform moment comparison]\label{lem:compare}
For every fixed \(f\), uniformly for monomials \(F\) of degree \(f\)
and \(0\le k\le J\), one has
\[
 \E_k F(X)=\mathcal G_p F+
 \begin{cases}
 O_f(N^{-1} L^{C_f}),& f\text{ even},\\
 O_f(N^{-1/2} L^{C_f}),& f\text{ odd}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
We use an induction on the accuracy, simultaneously for every fixed
degree. For \(\theta\ge0\) let the assertion at \(\theta\) mean
error \(O_f(N^{-\min(\theta,b_f)}L^{C_{f,\theta}})\), with
\(b_f=1\) for even \(f\) and \(1/2\) for odd \(f\).
It holds at zero by Lemma~\ref{lem:maximum}, the deterministic
bound \(|X_{ab}|\le\sqrt N\), and bounded Gaussian moments.
Suppose it holds at \(\theta<1\).

First, by \eqref{eq:local}, \eqref{poly} and the negligible
atypical contribution,
\begin{equation}\label{qstep}
 q_k=\E_k\mathcal W_\varnothing(X;p)+O(N^{-3})
     =Q(p)+O(N^{-\min(\theta,1)}L^{C_\theta}).
\end{equation}
Indeed for even \(e\) in the comparison use the even moment bound
with \(N^{v-e/2}\le1\), and for odd \(e\) there is at least an
extra \(N^{-1/2}\). Apply \eqref{normal0} with \(F=1\).
In using \eqref{poly} under the full law we use also that the
truncated polynomial is bounded by a fixed power of \(N\)
everywhere.

Take \(k\ge1,\ f\ge1\) and denote the successive unordered
pairs in \(F\) by \(e_1,\ldots,e_f\), allowing repetitions.
For \(I\subseteq\{1,\ldots,f\}\) let \(\partial I\) be the set
of odd-degree labels of its multiset of pairs, and \(F_{I^c}\)
the remaining monomial. Put \(p'=(k-1)/N,\ u'=1-p'\).
By exchangeability of the \(k\) rows replace \(X_{e_1}\) by
\(k x_{ka}x_{kb}/\sqrt N\) in the expectation, for \(e_1=ab\).
Expand every other variable as its value on the first \(k-1\)
rows plus the last sign product divided by \(\sqrt N\).
Summing the last row by \eqref{eq:local} yields
\begin{equation}\label{delete}
 \E_k F=
 \frac p{q_{k-1}}\sum_{I\ni1}
 N^{1-|I|/2}\,
 \E_{k-1}\!\left[F_{I^c}\mathcal W_{\partial I}(X;p')\right]
 +O_f(N^{-3}).
\end{equation}
All \(X\)'s on the right refer to height \(k-1\). The typical
bound on \(F_{I^c}\) is logarithmic and the outside multiplier is
at most \(\sqrt N\), justifying the stated error.

For clarity we keep track of parities in \eqref{delete}.
A shape with \(e\) edges, \(v\) free labels and \(h=|\partial I|\)
has, after summing its labels, a scale at most \(C N^{-a}\), where
\[
 a=(|I|+e)/2-1-v\ge |I|/2-1+h/4\ge0 .
\]
The last inequality uses \(h=2\) for \(|I|=1\).
The new monomial degree is \(f-|I|+e\), with the same parity as
\(f\) for integral \(a\) and opposite parity for half-integral
\(a\). Thus the induction at \(\theta\) replaces each expectation
by its comparison value with error
\(O_f(N^{-\min(\theta,b_f)}L^{C})\) after scaling, before the
common factor \(p/q_{k-1}\). Indeed when \(f\) is even and the
new degree is odd, the extra factor \(N^{-1/2}\) compensates for
the weaker estimate. By \eqref{qstep} we can also replace
\(q_{k-1}\) by \(Q(p')\) with this accuracy since \(q_{k-1}=1+o(1)\)
and the scaled Gaussian sums are bounded.

For the Gaussian terms, positive \(a\) contributes \(O_f(N^{-b_f})\)
in total, since any half-integral \(a\) for even \(f\) has zero
Gaussian expectation. The only possibilities at \(a=0\) are
\(I=\{1\}\) and \(I=\{1,j\}\) with \(e_j=e_1\).
For odd \(f\) these too give zero. For even \(f\),
\eqref{normal0}--\eqref{normal2} give the answer
\[
 p\left[-\frac1{u'}\mathcal G_{p'} F
       +\sum_{j>1:\ e_j=e_1}\mathcal G_{p'}F_{\{1,j\}^c}\right]
       +O_f(N^{-1}),
\]
apart from the replacement errors. One may apply the two formulas
to the full sums for these \(I\), since their \(a>0\) portions
already satisfy the same error bound.
Changing \(p'\) to \(p\) costs \(O_f(N^{-1})\), by the polynomial
Gaussian moments. The displayed main term now equals
\(\mathcal G_p F\), since
\(\mathcal G_p F=pu\sum_{j>1:\ e_j=e_1}\mathcal G_p F_{\{1,j\}^c}\)
and \(1-p=u\). This identity also holds at \(p=0\) by continuity.
The remaining errors have gained the factor \(p\le N^{-\delta}\),
so the assertion holds at \(\theta+\delta\).
The empty monomial and height zero are exact at every stage.
Only finitely many stages are needed. Although the required
degrees grow backwards through the induction, each stage invokes
only finitely many fixed degrees for any specified target.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use \eqref{qstep} with the completed moment comparison to obtain
\(q_k=Q(p_k)+O_\delta(N^{-1}L^{C_\delta})\).
Since \(Q(p_k)\) is bounded away from zero, take logarithms
and sum over \(0\le k<M\). The product of the \(A_k\)'s is
\(A_{M,N}\). Restoring \(Z_*(p_k)\) from \(V_k\) gives
\eqref{main} with logarithmic error \(O_\delta(M L^{C_\delta}/N)\),
which tends to zero uniformly in the stated range.
\end{proof}

\section{Uniform bounds for a logarithmic separation}
\label{sec:quant}
We now let both the expansion degree and the number of comparisons
grow with \(N\). We give one sufficient logarithmic exponent to
make the dependence of the estimates explicit. We have made no
attempt to minimize it.

\begin{theorem}\label{thm:log}
For \(4\mid N\) and \(1\le M\le N/(\log N)^{128}\), the logarithm of
the ratio of \(|\cB_M(N,2)|\) to the product in \eqref{main},
including \(A_{M,N}\), is \(O(M/N)\) uniformly as \(N\to\infty\).
\end{theorem}

\begin{proof}
Throughout this proof put
\[
 J=\lfloor N/L^{128}\rfloor,\quad p_*=J/N,\quad
 D=\lceil L/\log L\rceil,\quad r=L^{-16}.
\]
Use \(D\) as both the truncation order and the number of moment
comparisons. All constants below are absolute once the scalar cutoffs
are fixed. The estimates also hold at height zero by direct evaluation.

\subsection*{Analytic and graph estimates}
Lemma~\ref{lem:exp} applies with \(d=D\) and up to six marks.
At \(t=1\) the error for each observable is at most
\begin{equation}\label{eq:cost}
 N^2 L^{24(D+1)}p^{(D+1)/2}\le N^2 L^{-40(D+1)}\le N^{-38}.
\end{equation}
In particular no constant from a fixed-order Taylor theorem is
being used at order \(D\).

For \(1\le e\le D+1\), we bound the sum of absolute scalar
coefficients of the graph shapes \emph{before} label summation.
Remove the common factor \((t/(1-tp))^e\) from Section~\ref{sec:exp}.
For the original series, its unmarked logarithm, and its marked
quotient, a bound including the cost of removing distinctness is
\begin{equation}\label{eq:power}
             C^e(2e+6)^{2e}\big((2e)!\big)^2\le L^{7e}.
\end{equation}
The same bound holds for the original series at \(t=1\) with the
factor \((1-p)^{-e}\) included, by increasing the absolute \(C\).

To see this, generate each factor by ordered oriented edge lists
from the exponential of the differential operator. The divisors for
a list of length \(a\) are \(2^a a!\), including the orientations
of nonloops in the summation. Expand the logarithm or reciprocal
in powers of the unmarked series minus one. Each factor then uses at
least one edge, as does a nonempty marked numerator, since
\(\chi_0=0\). For an empty marked set the quotient is just one.
Concatenate the lists and record their cuts in at most \(2^e\) ways.
Name the free vertices by order of first occurrence and reserve up
to six names for marks. This gives at most \((2e+6)^{2e}\) lists of
endpoints, with coincidences across factors recorded. The absolute
scalar derivatives at \(s=0\) of order \(a\ge1\) are at most
\(C^a a!\) by \eqref{even}--\eqref{odd}. Their orders sum to \(2e\),
so their product costs at most \(C^{2e}(2e)!\).

For a connected sum first cancel disconnected supports as in
Section~\ref{sec:exp}. To sum over all assignments in place of
injections, use the partitions of the at most \(2e\) active vertices,
with coefficient \(\prod_B(-1)^{|B|-1}(|B|-1)!\) over blocks \(B\).
Indeed these are the signed counts of permutations by their cycle
partitions. Summing signs on each equality class kills any class of
size greater than one. The sum of the absolute coefficients is at
most \((2e)!\). Partitions joining distinct prescribed labels give
zero. This proves the scalar bound \eqref{eq:power}, since
\(2(D+1)+6\le L\) for all sufficiently large \(N\).

For the unmarked logarithm and the two-mark quotient the remaining
identifications preserve the degree conditions of Lemma~\ref{lem:graph}.
These are the only two cases where we need that lemma, including
the derivative of the unmarked logarithm. With four or six marks we
keep the injective sums and apply the direct bound on typical matrices
below. In all cases \(2e\ge 4v+|S|\) for \(v\) free active vertices
before identification.

\smallskip\noindent\emph{Uniformity of Proposition~\ref{prop:frame}.}
For \(R=P-pI\), apply Lemma~\ref{lem:graph} with
\(\rho=p,\ m=m_\infty,\ U_0=T\). At degree \(j\), the scalar
factor for \(e\) edges is \(\binom{j-1}{e-1}p^{j-e}\).
For the matching calculation let \(D_{\rm mat}\) denote the matrix
called \(D\) in Proposition~\ref{prop:frame}, and let
\(D'=(I-P)D_{\rm mat}(I-P)\). For \(p>0\), use
\[
 A=(R+pxD')/2,\qquad |x|\le1,\qquad
 \rho=m=p,\qquad U_0=C(T+p^2\norm{D_{\rm mat}}_{\Frob}^2).
\]
Indeed \(\norm{D'}_{\op}\le1\),
\(\norm{D'}_{\Frob}\le\norm{D_{\rm mat}}_{\Frob}\), and every
row of \(R\) has squared norm \(pu\). These facts give the required
entry, row and operator bounds and both sums in \(U_0\).

For a polynomial \(B\) of degree at most \(e\),
\(|[x]B|\le e(e+1)\sup_{[-1,1]}|B|\). Expand \(B(\cos\theta)\)
in cosines, bound each nonconstant coefficient by twice the supremum,
and differentiate at \(\theta=\pi/2\).
By the covariance identity, at degree \(j\) we use at most \(j+1\)
edges and pay \(2^{e+1}e(e+1)/p\) to undo the scaling, extract the
coefficient and restore the factor two. The scalar power before
division by \(p\) is \(p^{j+1-e}\). For \(j\ge24\) the resulting
exponent of \(p\) is at least
\[
 j-e+\max(0,(e-4)/4)\ \ge\ (j-7)/4\ \ge\ j/8 .
\]
This lower bound also works for the two ordinary sums, which use
\(e\le j\) and have no interpolation loss.

Combining \eqref{eq:power} with the binomial bound \(2^j\), the
interpolation factor apart from \(p^{-1}\), and the sum over \(e\),
the absolute cost at degree \(j\ge24\) is bounded by
\[
 L^{10(j+1)}p^{j/8}\le L^{10-6j}
\]
times \(T,\ m_\infty\), or \(T+\norm{D_{\rm mat}}_{\Frob}^2\),
respectively. These coefficients are summable uniformly. For
\(j<24\) use the fixed-order proof with the unscaled \(R+xD'\).
The entrywise errors in \eqref{eq:cost} remain negligible since
\(\sum_{a,b}|D'_{ab}|\le N\norm{D'}_{\Frob}\le N^{3/2}\).
Also \(N^2e^{-c/p_*}\) is smaller than any fixed inverse power.
Thus Proposition~\ref{prop:frame} holds with absolute constants.

\subsection*{Exceptional sets and the polynomial on typical matrices}
The covering and slice arguments use \(h=O(\sqrt{p_*L})=o(1)\),
\(JL=o(N)\), \(Ne^{-c/p_*}=o(1)\) for each fixed \(c>0\), and
the constants of Proposition~\ref{prop:frame}. In the iteration of
Section~\ref{sec:transfer} put \(\rho=JL^7/N\le L^{-121}\)
and stop at the first \(i\) with \(J\rho^i\le L\), which occurs
by \(D\). At each step up to and including the last,
\[
 m_i/m_{i-1}\le 2/3,\qquad
 J m_{i-1}L^4/(Nm_i)\le 2 L^{-3}
\]
for large \(N\). These follow from \(J\rho^{i-1}>L\), the ceiling
in \(m_i\), and \(m_0=J\). Within the preceding restricted measure
the new terminal errors are at most \(e^{-c' m_iN}\) with a single
\(c'>0\). If the preceding removed mass is bounded by
\(e^{-c m_{i-1}N}\), it is at most \(e^{-3c m_iN/2}\).
Choose \(0<c<c'/2\). In \eqref{eq:last} the additional logarithmic
cost is \(O(L+JL+Jm_iL^4)=o(m_iN)\) uniformly. This proves
\eqref{eq:iteration} with \(c_i=c\) throughout. The last loss is
\(O(L^5)\), so \(JL^5=o(N)\) gives Proposition~\ref{prop:regular}.
The restricted moment estimate in Proposition~\ref{prop:local}
still gives arbitrary fixed inverse powers of \(N\). This also gives
the lower bound on \(z_k\) in Section~\ref{sec:tails}.

In Lemma~\ref{lem:maximum} replace \(L\) in the threshold by \(L^3\)
and take \(q=\lceil c_0L^6\rceil\). For \(k\le L^6\) use the
deterministic bound on \(S\). For larger \(k\) the same absorption
works, since \(k/N\le p_*=o(1)\), \(N^{1/q}=O(1)\), and
\(k^{2q}e^{-cN}\le e^{-cN/2}\). The enlarged typical set satisfies
\[
 \max |X_{ab}|\le\sqrt p\,L^3,\qquad T\le p^2 L^{12},
 \qquad \PP_k(\text{atypical})\le e^{-cL^6}.
\]
As in Section~\ref{sec:tails} this implies \(q_k=1+o(1)\) uniformly.

For at most six marks we claim \eqref{poly} with error \(O(N^{-30})\)
on this set. For \(e\) edges the typical label bound is
\(N^{v-e/2}p^{e/2}L^{3e}\), where \(v\) is the number of free active
vertices and \(v\le e/2\). Use the injective forms in
\eqref{eq:power}. For both the logarithm and the quotient each
positive Taylor degree \(j\le D\) costs at most
\[
 \sum_{e=1}^j L^{10e}p^{e/2}\binom{j-1}{e-1}p^{j-e}
 \le (L^{12}\sqrt p)^j.
\]
Put \(b=L^{12}\sqrt p\le L^{-52}\). On \(|t|=1/(2b)\) both
truncated polynomials are bounded by two in absolute value.
Exponentiate the logarithm polynomial and multiply by the quotient
polynomial. The tail past degree \(D\) at \(t=1\) is \(O((2b)^{D+1})\)
by Cauchy's estimate. This step concerns only polynomials and their
exponentials. For the true observables at one use \eqref{eq:cost}.
The remaining coefficients through degree \(D\) give precisely
\eqref{graphs} through that Taylor degree.

To restore the full factor \((1-p)^{-e}\) for \(1\le e\le D\),
use the binomial series. The total cost is bounded by
\[
 \sum_{e=1}^D 2^{e+1}(2p)^{D-e+1} L^{10e}p^{e/2}
     \le D\,2^{D+2}(L^{10}\sqrt p)^{D+1}.
\]
Both tails are \(O(N^{-30})\), proving the claim.

\subsection*{Moment comparison at increasing degree}
Write \(Y_{ab}=X_{ab}/r\), and let \(\mu_p\) denote expectation
on independent centered normals of variance \(pu/r^2\) indexed by
unordered pairs. The choice \(r=L^{-16}\) gives three useful bounds,
\[
 L^7r=L^{-9},\qquad
 p/r^j\le L^{-80}\quad(1\le j\le3),\qquad p/r^4\le L^{-64}.
\]
The first absorbs the shape count. The second absorbs the number
of subsets used in the comparison, and the third controls the tail
of the deletion identity.

On typical matrices \(\max|Y_{ab}|\le L^{-45}\). Every comparison
monomial \(F\) of degree at most \(L^2\) satisfies \(\mu_p|F|\le1\).
Indeed the standard deviations are at most \(L^{-48}\), so
H\"older and the scalar normal moment bound suffice, also for repeated
pairs. Off the typical set the deterministic bound
\(|Y_{ab}|\le\sqrt N/r\) gives \(\exp(O(L^3))\) for these monomials.
The same bound covers the truncated graph polynomials by
\eqref{eq:power} and the crude \(N^{2e}\) label count. It also
covers the sum over at most \(2^{L^2}\) subsets and the deletion
multipliers below. Consequently the regular atypical contribution
is smaller than any fixed inverse power even with the \(e^{CL}\)
extension bound. For irregular matrices use the \(e^{-cN}\) probability
with the crude extension bound \(e^{CJL}\).

Let \(f_i=2D^2-iD\), \(0\le i\le D\), and set
\[
 E_i=\max_{k,F} N^{b_f}\left|\E_k F(Y)-\mu_p F\right|,\qquad
 b_f=\begin{cases}1&f\text{ even},\\1/2&f\text{ odd}.\end{cases}
\]
The maximum is over \(0\le k\le J\) and monomials \(F\) of
degree \(f\le f_i\). We have \(f_0+2\le L^2\) for large \(N\).
We prove, with one absolute constant,
\begin{equation}\label{eq:recq}
 E_0\le3N,\qquad E_{i+1}\le C+L^{-3}E_i \quad(0\le i<D).
\end{equation}
The initial bound follows from the preceding estimates.

\smallskip\noindent\emph{Shape sums and the denominator.}
In \(\mathcal W_S(rY;p)\), count at most \(N^v\) assignments for
each shape and extract its power \(N^{v-e/2}\).
At \(e\) edges the sum of the remaining absolute scalar coefficients,
before evaluating the monomials in \(Y\), is at most
\[
                      L^{7e}r^e=L^{-9e}.
\]
In taking expectations we use the absolute first moment bound above
for Gaussian monomials and \(E_i\) for comparison errors.
At leading order the relative cost of a coincidence of a free
label with one of the prescribed labels or with a label of \(F\),
including the error in replacing the injective count by \(N^v\),
is at most \(C(f+e+6)^2/N\) in the counting bound. This follows
by a union bound on pairs of labels with one free endpoint.

For every \(0\le i\le D\) we have
\[
              |q_k-Q(p)|\le C(1+E_i)/N .
\]
Indeed use \eqref{poly} with no marks, and note \(f_i\ge D\).
For even \(e\) the comparison error is at most \(E_i/N\) before
weights. For odd \(e\) the scale \(N^{v-e/2}\le N^{-1/2}\)
supplies the other half-power. In the Gaussian sum the nonleading
even terms cost \(O(1/N)\) and the odd terms vanish. The leading
coincidence error is \(O(1/N)\), since
\(\sum_{e\le D}(e+6)^2 L^{-9e}=O(1)\).
The factors \(r\) in the edges restore variance \(pu\), so the
cycle computation \eqref{eq:cycles} is unchanged. Its tail, also
after reserving one edge for a marked pair, is bounded by
\(O((C p_*)^{\lfloor D/2\rfloor})=O(N^{-60})\), by the absolutely
convergent series for the exponential at \(|p/u|\le1/2\).
This proves the denominator estimate. Both \(q_k\) and \(Q(p)\)
are already bounded away from zero independently of \(E_i\).

\smallskip\noindent\emph{Deletion before approximation.}
Fix \(k\ge1\) and \(1\le f\le f_{i+1}\). Use the pairs and subsets
from \eqref{delete}, and for a prefix of height \(k-1\) write
\[
 \Gamma_S(H)=V_{k-1}^{-1}\sum_{x:\,Hx=0}\prod_{a\in S}x_a .
\]
Row exchangeability gives the exact identity
\[
 \E_k F(Y)=\frac{p}{q_{k-1}}\sum_{I\ni1}
   N^{1-j/2}r^{-j}\,
   \E_{k-1}\big[F_{I^c}(Y)\Gamma_{\partial I}(H)\big],
   \qquad j=|I|.
\]
For \(j\ge4\), use \(|\Gamma_S|\le\Gamma_\varnothing=1+o(1)\)
on the typical set and the negligible atypical estimate above.
The typical contribution is bounded by
\[
 CpN\sum_{j\ge4}\left(\frac{f}{r\sqrt N}\right)^j
 \le \frac{C f^4p}{Nr^4}\le \frac{C L^{-56}}{N}.
\]
In particular this step never calls for an expansion with a growing
number of marks.

For \(j\le3\) there are at most six marks and at most \(C L^6\)
choices of \(I\). Put \(p'=(k-1)/N,\ u'=1-p'\).
Proposition~\ref{prop:local} and the typical polynomial estimate
replace \(\Gamma_{\partial I}\) by
\(\mathcal W_{\partial I}(rY;p')\) at total cost \(O(N^{-28})\)
including the factors outside. The new degree \(f'=f-j+e\) is
at most \(f_{i+1}+D=f_i\). As in Section~\ref{sec:mom}, the net
power of \(N\) and the parity relation are
\[
 N^{-a},\qquad a=(j+e)/2-1-v\ge0,\qquad a+b_{f'}\ge b_f .
\]
The last inequality follows since \(f'\) and \(f\) have different
parity only for nonintegral \(a\). After multiplying by \(N^{b_f}\),
the cost of replacing the moments is at most
\[
 C L^6 L^{-80}\sum_{e=0}^{D} L^{-9e} E_i\le C L^{-74}E_i .
\]
For the replacement of \(1/q_{k-1}\) by \(1/Q(p')\), use the
denominator estimate on the resulting Gaussian sum. Its absolute
value before division is at most \(C L^{-74}\), and \(b_f\le1\).
The scaled denominator error is thus at most \(C L^{-74}(1+E_i)\).
This order of the two replacements avoids a product of errors.

\smallskip\noindent\emph{Gaussian main terms.}
After comparison every term with \(a>0\) has scale at most
\(N^{-b_f}\) or vanishes. In fact a nonintegral \(a\) for even \(f\)
gives an odd Gaussian moment. For \(a=0\) the total cost of label
coincidences is bounded by \(C L^{-74}(f+D+6)^2/N=O(1/N)\).
For odd \(f\) all \(a=0\) terms vanish. For even \(f\) the only
possibilities are \(I=\{1\}\), with both marks of degree one, and
\(I=\{1,\ell\}\) with \(e_\ell=e_1\). Away from coincidences the
two marks must be joined to each other for the Gaussian moment
to survive. Their contribution after removing \(N^{-1/2}\) is
\(-rY_{ab}/u'\) for \(e_1=ab\). The free components give \(Q(p')\)
up to the tail already bounded. Cancelling the denominator leaves
\[
 -\frac{p}{u'}\mu_{p'}F+
       \frac{p}{r^2}\sum_{\ell>1:\ e_\ell=e_1}
                                  \mu_{p'}F_{\{1,\ell\}^c}.
\]
To replace \(p'\) by \(p\), differentiate a Gaussian monomial moment
with parameter \(x\in[p',p]\). Each pair of equal variables can be
removed once, leaving a moment bounded by one and the factor
\((1-2x)/r^2\). Hence the derivative is bounded by \(C f^2/r^2\),
including at zero by polynomial continuation. The change in the
display, including \(1/u'\), is at most
\(C(1+f)^3p/(Nr^4)=O(1/N)\). At \(p\) the expression is exactly
\(\mu_p F\) by the Gaussian recurrence with variance \(pu/r^2\).
The empty monomial and height zero require no comparison.

Collecting these estimates gives \(E_{i+1}\le C+C L^{-74}E_i\),
which implies \eqref{eq:recq} for sufficiently large \(N\).
Therefore
\[
 E_D\le 2C+3N L^{-3D}=O(1).
\]
Use the denominator estimate once more with \(i=D\), for which
\(f_D=D^2\ge D\). We obtain \(q_k=Q(p_k)+O(1/N)\) uniformly.
Taking logarithms and summing over \(0\le k<M\) proves the theorem.
\end{proof}

\subsection*{Failure of the product at logarithmic separation}
Write \(\mathcal A(M,N)\) for the product on the right of
\eqref{main}, including \(A_{M,N}\) and omitting the relative error.
Let \(N=2^\ell\) and \(M=\lfloor cN/\log N\rfloor\) for fixed \(c>0\).
Then \(N/M\to\infty\). By \eqref{scalars}, the correction terms in
\(\log\mathcal A\) sum to \(O(M^3/N)\), so
\begin{align*}
 \log\mathcal A(M,N)
 &=MN\log2-\tfrac14 M(M-1)\log N+O(M^2+M^3/N)\\
 &=\left(c\log2-\tfrac{c^2}{4}+o(1)\right)\frac{N^2}{\log N}.
\end{align*}
For \(c>4\log2\) the product tends to zero. Yet the first \(M\) rows
of the Sylvester matrix of order \(N\) already give a member of
\(\cB_M(N,2)\). This sequence has \(t/n\to\infty\) but
\(t/n^\alpha\to0\) for each fixed \(\alpha>1\), where \(n=M\)
and \(t=N/4\). Thus it lies in the endpoint regime and outside every
fixed-exponent regime of the corollary. It rules out this product at
the endpoint, leaving the possibility of a different uniform formula
open.

\section*{AI Acknowledgement}
ChatGPT Astra 6.3 was used to derive these results and to draft most of
this manuscript.

\bibliographystyle{plainnat}
\bibliography{hadamard_counting_exponent}
\end{document}